\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Beyond three-quarters for non-Hecke quantum limits on division-algebra quotients of SL(3,R)},pdfauthor={Qian Peng and Peiwei Wu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\fraka}{\mathfrak a}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ve}{\varepsilon}
\newcommand{\normp}[1]{\lvert #1\rvert_+}
\newcommand{\ex}[1]{\langle\Omega,#1\Omega\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Op}{Op}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dist}{dist}

\title{Beyond three-quarters for non-Hecke quantum limits on
division-algebra quotients of \(\mathrm{SL}(3,\mathbb R)\)}
\author{Qian Peng\thanks{Email: \texttt{qianpeng@student.unimelb.edu.au}.}
\and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle
\begin{abstract}
For joint eigenfunctions with uniformly regular spectral directions on
compact quotients of \(\mathrm{SL}(3,\mathbb R)\) arising from degree-three
division algebras over \(\mathbb Q\), every microlocal limit has Haar
weight \(c > 3/4 + 10^{-14}\) and assigns mass \(< 1/4 - 10^{-14}\)
to every countable union of periodic flats, without a Hecke hypothesis.
Radial generators realize all observations on one Hilbert space.
At critical separation, compression to the zero-entropy carrier
forces invariance along opposite roots.
A cubic determinant estimate and localization at two scales extend the
comparison beyond critical separation for selected orbit records.
Integer inequalities on two hexagonal grids and four simultaneous
anchor comparisons give the strict bound. For a finite union of periodic
flats of limiting mass \(q\), we prove
\(\limsup_{h\to0} M_h(h^s)\le(1-2s)^2 q\) for \(0<s<1/2\).
Here \(h\) is the reciprocal spectral norm and \(M_h\) measures tube
mass using Gaussian packets. We apply the planar Brunn--Minkowski
inequality to connected components.
On \([249/500,1/2)\) one may replace \(q\) by \(\min(q,0.245)\).
An unread measurement of mesh \(r\) at a critical wall suppresses the
periodic projection to order \(r^2\). A noncommutative model of Haar
weight \(65/81\) attains the relative tube bound and exhibits the
remaining off-diagonal interference.
\end{abstract}

\section{Quantum limits and logarithmic time}\label{sec:intro}

Let \(G=\SL(3,\R)\), \(K=\SO(3)\), \(A\) the positive diagonal subgroup,
\(M=Z_K(A)\) the determinant-one diagonal signs, and \(\fraka=\log A\).
Fix a central division algebra of degree three over \(\Q\), a real
splitting and an order. Let \(\Gamma\) be a torsion-free cocompact lattice
in \(G\) contained in the norm-one group of this order. Write
\[
 X=\Gamma\backslash G/K,\qquad Y'=\Gamma\backslash G,\qquad
 Y=\Gamma\backslash G/M,\qquad \pi:Y'\longrightarrow Y .
\]
Haar probabilities on \(Y'\) and \(Y\) will be denoted by \(m'\) and \(m\).
We call a compact \(A\)-orbit in \(Y\) a periodic flat.

Consider \(L^2\)-normalized simultaneous eigenfunctions \(\psi_h\) on \(X\)
of the algebra of invariant differential operators. If \(\nu_h\) is the
Harish-Chandra parameter, use the trace pairing, order its imaginary
entries, and put
\[
 h=\|\operatorname{Im}\nu_h\|^{-1}\longrightarrow0,\qquad
 \min_{i\ne j} h|\operatorname{Im}(\nu_{h,i}-\nu_{h,j})|\ge c_0>0,\qquad
 T=\log(1/h).
\]
We always pass to a subsequence with \(h\operatorname{Im}\nu_h\to\lambda\)
and a fixed microlocal limit. All the assertions apply to every such
subsequence. No Hecke operators enter the hypotheses.

For \(t\in\fraka\) use the coordinates and norm
\[
 u=t_1-t_2,\qquad v=t_2-t_3,\qquad
 \normp{t}=\max(|u|,|v|,|u+v|).
\]
The signed roots are the six forms \(\pm u,\pm v,\pm(u+v)\).
A unit wall \(W\) is one of the vertices
\[
 \cV=((1,0),(0,1),(-1,1),(-1,0),(0,-1),(1,-1)).
\]
A site \(x\) denotes physical time \(Tx\). We reserve \(F_J\) for the
right action of \(\exp J\) in physical time. Distances of sites use
\(\normp{\cdot}\). On \(Y\) we fix a smooth Riemannian metric.

\begin{theorem}[Haar weight]\label{thm:haar}
On the regular shell identified with \(Y\), each limit is an
\(A\)-invariant probability of the form
\[
 \mu=c\,m+p\,\mu_0,\qquad c+p=1,\qquad c>3/4+10^{-14}.
\]
If \(p>0\), the probability \(\mu_0\) has zero entropy for every wall map.
For each unit wall \(W\), \(h_\mu(F_W)=2c\). Every countable union of
periodic flats has mass at most \(p<1/4-10^{-14}\).
\end{theorem}

\begin{theorem}[Power tubes]\label{thm:tubes}
Let \(F\) be a finite union of periodic flats and \(q=\mu(F)\).
Let \(M_h(r)\) be the positive packet mass of its closed \(r\)-tube
as defined in Section~\ref{sec:packets}. For \(C>0\) set
\(m_s(C)=\limsup_{h\to0}M_h(C h^s)\) if \(0<s<1/2\), and \(m_0(C)=q\).
For any \(C,C'>0\) and \(0\le t<s<1/2\),
\begin{equation}\label{eq:relative}
 m_s(C)\le \left(\frac{1-2s}{1-2t}\right)^2 m_t(C').
\end{equation}
In particular \(m_s(C)\le (1-2s)^2q\). For \(249/500\le s<1/2\),
\[
 m_s(C)\le (1-2s)^2\min(q,0.245).
\]
\end{theorem}

\begin{theorem}[Critical measurement]\label{thm:measurement}
For a finite union \(F\) as above, in the limiting representation of
Section~\ref{sec:sites}
let \(P\) be the spectral projection of \(F\) at \(x\), and let
\(B_i\) be the spectral projections of any finite Borel partition
of mesh at most \(r\) at \(x+W\), for a unit wall \(W\). With
\(\Omega\) the original unit state, uniformly in the partition,
\[
 0\le\sum_i B_i P B_i\le Cr^2 I,\qquad
 \sum_{i\ne j}\langle B_i\Omega,P B_j\Omega\rangle=q+O(r^2).
\]
The same statements hold for the carrier of \(\mu_0\) constructed below,
with \(p\) in place of \(q\).
\end{theorem}

\subsection*{From entropy to comparisons of events}
Anantharaman and Silberman \cite{AS} obtained a Haar component for
regular quantum limits on these spaces by combining entropy bounds
with rigidity for the diagonal action. The relevant rigidity statement
identifies the positive-entropy ergodic components. It leaves open how
much of the limit can have zero entropy. We use the latter property to
find a full set for the remainder meeting each expanding wall leaf at
most once. Two observations of this set separated by one unit of
logarithmic time have orthogonal ranges.

To see the numerical difficulty, put open hexagons of radius \(1/2\)
at the points of the lattice generated by \((1,1),(2,-1)\) and translate
the lattice uniformly modulo a period. This stationary set avoids
distance one and has density \(1/4\), since the area of the unit ball
and the covolume are both three. The classical planar distance problem
is discussed in \cite[Section~3.1]{BBMP}. In our setting one has
joint binary distributions only on small sets of sites. We first obtain
a quantitative rigidity statement for these distributions by comparing
overlapping grids. To exploit it, we observe short stretches of a wall
trajectory, called records, and control their intersections with a neutral
root orbit. Theorem~\ref{thm:window} extends the operator exclusion to
balanced separations \(1+b\) for every \(0<b<1/4\), subject to a bound
on the number of records. Four tiles and their translates give the
strict gain in Theorem~\ref{thm:haar}.

For tubes, a decomposition by finite connected sets permits a planar
area comparison even when distant projections fail to commute.
Theorem~\ref{thm:measurement} concerns a change of state. In
Section~\ref{sec:boundary} we construct a noncommutative example with
\(p^*=16/81\) satisfying the indicated record and measurement restrictions.
It clarifies the additional information one would need to infer quantum
unique ergodicity from these arguments.

\section{Radial generators and the zero-entropy carrier}\label{sec:radial}

\subsection{The shell and the joint equations}
Use half-densities, identifying functions with them by the invariant
volume. The trace pairing identifies a cotangent fiber with the real
symmetric trace-free matrices. At a matrix with distinct eigenvalues,
ordered orthogonal diagonalization is unique modulo \(M\). Thus a regular
band of \(T^*X\) has coordinates \((y,z)\), with \(y=\pi(\Gamma g)\)
and \(z\) in the ordered chamber of \(\fraka\). Writing
\(\omega=g^{-1}dg\), the tautological one-form is \(\tr(z\omega)\).
For two tangent vectors expressed in this frame as \((U,a),(V,b)\),
the negative exterior derivative is
\begin{equation}\label{eq:symp}
 \tr(bU-aV)+\tr(z[U,V]).
\end{equation}
Indeed \(d\omega(U,V)=-[U,V]\). Contraction with \((J,0)\) for
\(J\in\fraka\) gives \(d\tr(zJ)\). Its time-one flow is
\(F_J(y,z)=(y\exp J,z)\). In particular all functions of \(z\) Poisson
commute.

Here are the fixed-scale conventions used below. On coordinate
half-densities in dimension \(d=5\) the Weyl kernel of \(a\) is
\begin{equation}\label{eq:weyl}
 (2\pi h)^{-d}\int e^{i(x-x')\cdot\xi/h}
           a((x+x')/2,\xi)\,d\xi .
\end{equation}
Use finitely many precompact charts, real exterior cutoffs \(\beta_i\)
with \(\sum\beta_i^2=1\), and smooth symbol extensions with a fixed
margin around each support. Sandwich the local kernels between the
two copies of \(\beta_i\) and sum, writing \(\Op_h\) for the result.
In this convention the Hamilton derivative has sign \((i/h)[P,\cdot]\).
For fixed symbols we use the Weyl calculus on half-densities
\cite[Chapters~4 and 14]{Zwo}. In particular sandwiching a real
symbol incurs no first-order term since the two first brackets cancel.
The coordinate-change formula in Section~\ref{sec:calculus} also gives
this fact for the subprincipal symbol.

Let \(D_j\), \(j=2,3\), be the invariant operators with principal symbols
\(d_j(z)=\tr(z^j)\), scaled by \(h^j\). They can be made by contracting
symmetrized covariant derivatives with the invariant tensors of these
polynomials, using momentum \(-i h\nabla\), and taking self-adjoint
parts. The adjoints are invariant and the principal symbols are unchanged.
Write \(D_j\psi_h=e_j\psi_h\). We recall why \(e=(e_2,e_3)\to d(\lambda)\)
where \(d=(d_2,d_3)\). In the normalized Harish-Chandra parametrization
the adjoint character has parameter \(-\overline{\nu_h}\) modulo the
Weyl group \cite[Chapter~IV]{Hel}. In fact the involution reverses the
order of factors and sends each real generator to its negative.
It interchanges the two triangular projections, whose half-sum shifts
have opposite signs, and changing the positive system acts by a Weyl
element. The character agrees with its adjoint in the unitary realization,
by taking the inner product on the joint eigenvector. The imaginary
entries of \(-\overline{\nu_h}\) are those of \(\nu_h\) in the same
order. Distinctness forces the comparing permutation to be the identity.
Thus \(\operatorname{Re}\nu_h=0\). On a spherical plane wave the terms
of highest degree in the parameter arise by differentiating its
exponential in every factor. They evaluate the principal polynomial at
\(\nu_h/i\), since the differential of the Iwasawa coordinate at the
basepoint is the diagonal projection. Differentiations of coefficients
and terms from the fixed half-sum shift have degree at most \(j-1\).
After scaling the error is \(O(h)\). Equivalently one can start directly
with the two real joint equations and \(e\to d(\lambda)\) regular.

The characteristic polynomial of \(z\) is
\(\xi^3-d_2(z)\xi/2-d_3(z)/3\), so the two principal equations select
just \(z=\lambda\) in this chamber. On a compact frequency set off this
shell, write a cutoff \(a\) as a sum of multiples of \(d_j-e_j\), with
multipliers \(a(d_j-e_j)/\sum_k(d_k-e_k)^2\). They have uniform fixed
seminorms for small \(h\). At large frequency divide instead by the elliptic
\(d_2-e_2\), using a multiplier of order \(-2\). Composition with the
joint equations gives \(O(h)\) on \(\psi_h\) in norm in both cases, since
the remainders after division are \(h\) times operators of order at most
zero. This proves tightness and the shell assertion. The positive packet
comparison in Section~\ref{sec:calculus} gives positivity on fixed
symbols. A cutoff equal to one near the shell consequently has expectation
tending to one and acts as the identity on \(\psi_h\) up to \(o(1)\).

\subsection{One family of propagators}
Choose a small convex neighborhood of \(d(\lambda)\) on which \(d^{-1}\)
is smooth. This is possible by the simple-root formula for the polynomial
above. Set \(z_e=d^{-1}(e)\). In these coordinates
\begin{align*}
 \tr((z-z_e)J)&=\sum_{j=2,3} b_j(z,J,e)(d_j(z)-e_j),\\
 b_j(z,J,e)&=\int_0^1 \tr\big((\partial_j d^{-1})(e+t(d(z)-e))J\big)\,dt .
\end{align*}
Multiply both coefficients by the same real radial cutoff, one on a
smaller band and supported strictly inside the chart. Extend by zero,
let \(C_j\) be the corresponding symmetric Weyl operators, and put
\[
 S_J=\sum_j C_j(D_j-e_j),\qquad P_J=(S_J+S_J^*)/2 .
\]
The products initially on smooth vectors extend boundedly by frequency
localization. All symbols have uniform fixed seminorms for bounded \(J\).
The generators are linear in \(J\). On the smaller band their principal
symbols are \(\tr((z-z_e)J)\).

\begin{lemma}\label{lem:generators}
Uniformly for bounded \(J,L\),
\begin{equation}\label{eq:cubic}
 S_J\psi_h=0,\qquad \|P_J\psi_h\|=O(h^2),\qquad
 \|[P_J,P_L]\|=O(h^3).
\end{equation}
For \(U_h(t)=\exp(iT P_t/h)\) and bounded \(t,s\),
\begin{equation}\label{eq:add}
 \|(U_h(t)-I)\psi_h\|=O(Th),\qquad
 \|U_h(t)U_h(s)-U_h(t+s)\|=O(T^2h).
\end{equation}
\end{lemma}
\begin{proof}
The equations kill \(S_J\psi_h\), and
\(S_J^*-S_J=\sum_j[D_j,C_j]\) has vanishing order-\(h\) symbol because
the principal symbols are radial. The half-density subprincipal symbols
of \(D_j\) are invariant, hence radial. Those of \(C_j\) vanish.
The product formula therefore makes both the principal and subprincipal
symbols of \(P_J\) radial throughout, including the cutoff region.
For Weyl products the term with \(k\) differentiations in each factor
changes by \((-1)^k\) on exchanging the factors, by antisymmetry of
the symplectic matrix. In a commutator through degree two only the
principal bracket and the two principal--subprincipal brackets remain.
All three vanish. The omitted fixed symbols give \(O(h^3)\) in norm.

Integrating the derivative of \(U_h(rt)\psi_h\) for \(0\le r\le1\)
proves the first estimate in \eqref{eq:add}. For \(B=iTP_t/h\),
\(C=iTP_s/h\), the left logarithmic derivative of \(e^{rB}e^{rC}\)
differs from \(B+C\) by
\(\int_0^r e^{wB}[B,C]e^{-wB}\,dw\).
Integrating after multiplication by \(e^{-r(B+C)}\) bounds the norm
error by \(\|[B,C]\|/2=O(T^2h)\).
\end{proof}

For a fixed smooth test inside the smaller band, the expectation of
\((i/h)[P_J,\Op_h(a)]\) is \(O(h)\) by \eqref{eq:cubic}. Passing to
the limit gives \(\int H_{\tr(zJ)}a\,d\mu=0\). Applying it also to
\(a\circ F_{rJ}\) and integrating in \(r\) gives \(A\)-invariance.

\subsection{Rigidity and the expanding wall leaves}
We use the following published positive-entropy input. For the inner
form considered here an \(A\)-ergodic probability on \(Y'\) having
positive entropy for a wall element is Haar. This is the inner-form
application of the measure rigidity theorem of Einsiedler, Katok and
Lindenstrauss \cite{EKL} in Anantharaman--Silberman
\cite[Section~6, Lemma~6.4 and the proof of Proposition~6.5]{AS}.
We specify the hypotheses relevant to this application. Let
\(\Gamma_0\) be the norm-one order group. It is discrete since the
order is a lattice in the real matrix algebra. The map
\(Y'\to\Gamma_0\backslash G\) has closed discrete fibers, which
are finite by compactness. A nonscalar element of the algebra
generates a field, since its finite-dimensional commutative algebra
has no zero divisors. Its degree
divides nine by the dimension formula for a vector space over that
field, and is at most three by the reduced characteristic polynomial.
It is therefore three, and separability in characteristic zero excludes
repeated eigenvalues. Thus the repeated-eigenvalue alternative in the
inner-form argument is absent. The equal block sizes there divide three.
Size one yields only diagonal translations of zero entropy, and size
three gives the full group.

For clarity, it suffices to apply the published rigidity input on
\(\Gamma_0\backslash G\). Projection preserves \(A\)-ergodicity and
the entropy of an individual wall map under this finite covering.
For the entropy assertion, label the \(d_0=[\Gamma_0:\Gamma]\)
sheets measurably using a finite cover by trivializing charts
disjointized in order. For a finite partition upstairs, record at
each base point the letters on all sheets and the permutation of
the sheets induced by the map to the next fiber. This is a finite
partition downstairs. Its length-\(n\) name and one initial label
determine the upstairs name. The entropy of the latter is therefore
at most the entropy of the former plus \(\log d_0\). Divide by \(n\)
and take suprema. The reverse inequality follows by pulling back
partitions.

If the projection is Haar, the original probability is dominated
by \(d_0 m'\), since the uniform lift assigns weight \(1/d_0\) to
each sheet and any conditional probability assigns at most one.
Its density in \(L^2(m')\) is fixed by \(A\). For each root element
\(u\), take \(a_n\in A\) with \(a_n u a_n^{-1}\to I\). In the right
regular representation the norm of the change of this density by
\(u\) equals that by \(a_n u a_n^{-1}\), hence vanishes by strong
continuity. The elementary root groups generate \(G\) by row
elimination. Thus the density is constant by transitivity, for
instance by smoothing on \(G\), and normalization gives \(m'\).
We use no quantitative lower bound for eigenfunction entropy from
the rigidity input.

Lift \(\mu\) uniformly over the finite \(M\)-fibers. The lift is invariant
since \(A\) commutes with \(M\). In its \(A\)-ergodic decomposition collect
the Haar components, of total weight \(c\), and project back to \(Y\).
The normalized remaining part, if present, has entropy zero for each
wall map by affinity of entropy under invariant disintegration and
monotonicity under factors \cite[Chapters~4 and 8]{Wal}. Equivalently
one may refine the disintegration for each map separately. This proves
the claimed decomposition before the numerical bound. We suppose
\(p=1-c>0\) in arguments involving the remainder.

For a vertex \(W\) define
\[
 U_W=\exp\operatorname{span}\{E_{ij}:W_j-W_i=1\}.
\]
The two indicated entries have a common row or a common column and
commute. The group contracts under backwards translation by \(W\).

\begin{lemma}\label{lem:leaf}
There exists an increasing union \(E\) of compact sets in \(Y\), of
full \(\mu_0\)-measure, such that for every \(y'\in Y'\) and every \(W\)
\begin{equation}\label{eq:leaf}
 \#\{w\in U_W:\pi(y'w)\in E\}\le1 .
\end{equation}
In particular \(m(E)=0\) and \(\mu(E)=p\).
\end{lemma}
\begin{proof}
Take finite partitions of mesh decreasing to zero. For each partition
we can arrange that the masses under \(\mu_0\) of the
\(e^{-n/2}\)-neighborhoods of its boundary are summable in \(n\).
Indeed start with finitely many small balls and vary each radius in
a positive interval preserving coverage and mesh. For a given center
the integral in the radius of the mass of the annulus of half-width
\(e^{-n/2}\) is at most \(2e^{-n/2}\), by integration first at each point.
Choose radii with finite sums and disjointize in order. Boundaries lie in
the union of the chosen spheres.

For each partition and \(W\), almost every backward orbit eventually
avoids the corresponding boundary neighborhoods by invariance and
summability. If \(X_j\) is the partition letter at \(F_{jW}y\), the chain
rule expresses the entropy per letter for a block of length \(n\) as
the average of \(H(X_0\mid X_{-1},\ldots,X_{-k})\) for \(0\le k<n\).
These decrease to the conditional entropy given the entire strict past,
by convergence of conditional probabilities for a finite alphabet.
The rate is zero. Thus the conditional distribution is a point mass
almost surely and a measurable function of the past predicts the
letter. Impose prediction at all integer times and the avoidance
conditions for all partitions and all six walls on a single full set.

Two points of this set at distance \(O(e^{-n})\) under the backwards
iterates have identical letters sufficiently far in the past, for
each fixed partition. Induction using the prediction gives equality of
their present letters. The shrinking mesh gives equality of the points.
This applies to two visits in \eqref{eq:leaf} because conjugation by
\(\exp(nW)\) on \(U_W\) multiplies its parameter by \(e^{-n}\).
Their lifts also coincide, since distinct sheets of the compact free
finite cover have a uniform positive separation, including after
translation. A nontrivial stabilizer in this root group would give
nonidentity stabilizers arbitrarily near the identity by the same
contraction, contrary to a uniform injectivity neighborhood on
\(\Gamma\backslash G\). Thus the two parameters agree. Integrating the
indicator along a bounded interval of a root subgroup and using right
invariance gives \(m(E)=0\). Inner regularity and finite unions give
the stated compact exhaustion.
\end{proof}

\section{Packet estimates through half time}\label{sec:calculus}

We give the norm estimates in some detail. At the endpoint one must
keep the same center for several factors. Above the endpoint we will
also need a bound independent of derivatives in one coordinate.

\subsection{Frames and norms}
Dilate local position and momentum about a phase point by using
\(\sqrt h\) as unit in both variables. Translation, modulation and
unitary dilation change \eqref{eq:weyl} into the parameter-one formula.
In these coordinates let \(Z=(q,p)\) and
\[
 \phi_Z(x)=\pi^{-d/4}e^{-|x-q|^2/2}e^{ip\cdot(x-q/2)},\qquad
 \cW u(Z)=\langle\phi_Z,u\rangle .
\]
Here \(\pi\) in numerical constants denotes the circle constant.
Integration first in \(p\) by Plancherel, then in \(q\) by the normalized
Gaussian integral, proves that \(\cW\) is an isometry for measure
\(dZ/(2\pi)^d\). In particular a product on the original space can be
computed by multiplying the corresponding packet kernels, since
\(\cW^*\cW=I\).

For a scaled symbol \(a\), a change to midpoint and chord in
\(\langle\phi_Z,\Op_1(a)\phi_{Z'}\rangle\), followed by the Gaussian
Fourier integral in the chord, gives, up to a constant phase,
\[
 \pi^{-d}\int a\big((Z+Z')/2+V\big)e^{-|V|^2}
              e^{i\langle\mathcal J(Z-Z'),V\rangle}\,dV ,
\]
where \(\mathcal J\) is a signed orthogonal symplectic quarter turn.
Indeed the product of the two real Gaussians is a Gaussian in the
midpoint times \(e^{-|\text{chord}-(q-q')|^2/4}\), which supplies the
momentum Gaussian and the frequency \(q-q'\). The two modulations
supply the other frequency \(p'-p\). If
\(|\partial^j a|\le C_j B h^{-\delta j}\) for all scaled derivatives
of order \(j\), \(\delta\ge0\), integrating along the frequency for
distances greater than one gives
\begin{equation}\label{eq:jump}
 |K_a(Z,Z')|\le C_N B h^{-\delta N}(1+|Z-Z'|)^{-N}.
\end{equation}
For \(\delta=0\) this gives an \(O(B)\) norm by row and column
integration with \(N>10\).

We will use the following amplitude version. A kernel with amplitude
\(a(x,x',\xi)\) having scaled derivatives through order 120 bounded by
\(B\) has norm at most \(C B\). Insert the two packets and use
\((1-\Delta_x)^{20},(1-\Delta_{x'})^{20}\) on the exponentials with
frequencies \(\xi-p,\xi-p'\). Then apply \((1-\Delta_\xi)^{20}\)
on the chord exponential, moving derivatives each time by parts.
Derivatives of the reciprocal weights are bounded by multiples of the
weights themselves. After absorbing Gaussian derivatives, the absolute
integrand is bounded by a constant times
\[
 B e^{-(|x-q|^2+|x'-q'|^2)/4}
 \langle x-x'\rangle^{-40}
 \langle \xi-p\rangle^{-40}\langle \xi-p'\rangle^{-40},
\]
where \(\langle u\rangle=(1+|u|^2)^{1/2}\).
At least one of the last two frequency distances is at least
\(|p-p'|/2\). Similarly use the triangle inequality through \(x,x'\)
for the position distance. Integration gives an integrable majorant
in \((q-q',p-p')\), proving the assertion. Smooth truncation followed by
the same bound justifies these integrations for bounded amplitudes.

\subsection{Transport and products}
Call \(\sigma\) a derivative bound in ordinary coordinates if all
derivatives of order \(k\) are \(O_k(h^{-\sigma k})\), including a
uniform bound at order zero. A test \(f\circ F_J\) has derivatives of
order \(k\) bounded by \(C_k e^{k\normp J}\). In fact a displacement
\(\exp Z\) on the right of the frame is changed into
\(\exp(\Ad(\exp(-J))Z)\), whose linear map on logarithms multiplies
entry \(ij\) by \(e^{J_j-J_i}\). Centered frame charts and their inverses
have uniformly bounded derivatives on compact subbands. The chain rule
gives the same bound for a smooth function of a normalized average using
the largest \(\normp J\). For a tube test of initial scale \(h^r\) one
adds \(r\) to the derivative exponent.

\begin{lemma}\label{lem:transport}
Suppose \(\sigma\le1/2\), and the support is in a fixed compact regular
subband on which the generator has the stated flow. If \(a_r=a_0\circ
F_{rD}\) satisfies the derivative bound uniformly on \(0\le r\le T\),
for bounded \(D\), then
\[
 U_h(D)\Op_h(a_0)U_h(D)^*=\Op_h(a_T)+o(1)
\]
in norm. The assertion holds for subintervals and varying bounded
directions. At \(\sigma<1/2\) products of a fixed number of such symbols
agree with quantized pointwise products up to \(o(1)\). Real nonnegative
symbols give operators bounded below by \(-o(1)I\), with norm at most
the supremum plus \(o(1)\).
\end{lemma}
\begin{proof}
Scaled derivatives are uniformly bounded. We spell out the chart errors.
For a change \(x\mapsto\kappa(x)\) and chord \(v=x-x'\), put
\(A=\int_0^1 d\kappa(x'+tv)\,dt\). The substitution \(\eta=A^t\xi\)
preserves the linear phase. At \(m_0=(x+x')/2\) the transformed
midpoint and \(A\) differ from \(\kappa(m_0)\) and
\(d\kappa(m_0)\) by smooth multiples of two chord factors, by symmetric
Taylor expansion. The half-density multiplier
\[
 |\det d\kappa(x)\det d\kappa(x')|^{1/2}/|\det A|
\]
is \(1+O(|v|^2)\) with the same factorization. For short chords all
intermediate maps are smooth with bounded derivatives. A first
Taylor difference in the test costs one derivative. Moving the two
chord factors onto the momentum amplitude by parts costs at most two
more, with a factor \(h^2\). The result and its first 120 scaled
derivatives are \(O(h^{2-3\sigma})\), so the amplitude bound applies.
Moving a smooth exterior multiplier to the midpoint similarly costs
\(O(h^{1-\sigma})\) with one chord. Outside a fixed chord margin repeated
momentum integrations give \(O(h^N)\) in norm for every \(N\), since
each gains \(h^{1-\sigma}\) and the chart supports are fixed.

In a chart expand the fixed principal symbol of the generator in phase
Fourier exponentials. For \(e^{i\langle k,Z\rangle}\), substitution
in \eqref{eq:weyl} gives its product with the test symbol shifted by
\(\pm h\mathcal J k/2\), with opposite signs in the two orders. The odd
difference divided by \(h/i\) has first term the Hamilton derivative,
and remainder bounded in scaled seminorms by
\(C h^{2-3\sigma}\) times a polynomial in \(|k|\), by the integral
third-order Taylor formula. The Fourier transform of the smoothly
localized generator decays faster than every power. The subprincipal
term has an extra \(h\), hence costs \(O(h^{1-\sigma})\) by the
first-order difference. A bounded \(O(h^2)\) operator remainder costs
\(O(h)\) after division. For an exterior cutoff \(\beta_i\), the two
commutators acting on it contribute
\(2\beta_i(H_{P}\beta_i)a_r\) to leading order, with \(P\) denoting
the principal symbol. Multiplication by a fixed symbol incurs the
first-order error \(O(h^{1-\sigma})\), by the same Fourier translation
formula. The chart comparison just proved lets us sum these terms on
overlaps, where their sum vanishes by \(\sum\beta_i^2=1\). The other
terms already quantize \(H_P a_r\) with the original square partition.
In particular no chart error is divided by \(h\).
Conjugate \(\Op_h(a_r)\) by \(\exp(-irP_D/h)\) on the left and its
inverse on the right. Differentiation cancels the Hamilton term and
integration costs at most \(CT(h^{2-3\sigma}+h^{1-\sigma})=o(1)\).

For \(\sigma<1/2\), each positive-order scaled derivative of order
\(k\) is \(O(h^{k(1/2-\sigma)})\). In the scaled Weyl product the
oscillatory integrand is
\(\pi^{-2d}e^{2i\langle\mathcal J V,W\rangle}a(Z+V)b(Z+W)\).
Subtract \(a(Z)\) in the first factor, whose constant contribution is
\(a(Z)b(Z)\) by Fourier inversion. The difference and its derivatives
are bounded by \(C h^{1/2-\sigma}(1+|V|)\). Integrate by parts with
\((1-\Delta_V)^N,(1-\Delta_W)^N\), dividing by the corresponding
\((1+4|W|^2)^N,(1+4|V|^2)^N\). Taking \(N>12\) makes both integrals
absolutely convergent, also after any fixed number of \(Z\)-derivatives.
Equation~\eqref{eq:jump} proves the norm error. Localizing on overlaps
and summing the squared partition gives the global assertion.

Finally \(\cW^*a\cW\) is positive for \(a\ge0\) and has norm at most
\(\|a\|_\infty\). Substitution of the Gaussian kernel shows that its
Weyl symbol is convolution with \(\pi^{-d}e^{-|Z|^2}\) in scaled
variables. The same first derivative estimate gives an \(o(1)\)
difference in every fixed scaled seminorm, and for fixed symbols
even \(O(h)\) by the vanishing first moment. The square partition
preserves the quadratic form bounds. This proves the lemma.
\end{proof}

\subsection{Products at the endpoint}\label{sec:blocks}
We record precisely how local models control a product at
\(\sigma=1/2\). Work first in a common chart. Divide scaled phase space
into cubes of fixed side \(L>1\). In \eqref{eq:jump} the part at distance
greater than \(L\) has norm \(O_N(L^{10-N})\). A word of length \(k\)
with these jumps removed only connects cubes within \(k\) steps in
each coordinate, up to a fixed enlargement. One can restrict each
intermediate variable to this enlarged set for the given outer cubes,
with an error tending to zero as \(L\to\infty\). The number of neighboring
blocks per row and column is bounded in terms of \(k,d\), independently
of \(L\).

Keep a common center in the input cube. For fixed \(L\) suppose along
a sequence of such centers the scaled symbols converge locally uniformly
to models with the same uniform scaled derivative bounds. On the enlarged
cubes the packet kernels converge uniformly by the Gaussian formula,
first discarding the Gaussian outside an arbitrarily large fixed ball.
Thus the blocks converge in norm there, since the volumes are fixed.
For the models we can undo the intermediate restrictions with the same
jump estimate. The two exterior restrictions are contractions. Consequently
the limsup of the norm of a fixed word, or a fixed sum of words of
positive length, is bounded by a constant times the supremum of the
norms of the corresponding whole model expressions. Indeed take blocks
approaching the largest block norm, pass to a convergent sequence of
center data, use the row and column bound for the matrix of block norms,
and then let \(L\to\infty\). It suffices that such convergent subsequences
exist for every sequence of centers. The constants multiplying the
model norms count only neighbors, words and chart overlaps. Symbol
seminorms occur in errors discarded before taking this bound.

For clarity, to reduce to a common chart one can localize the output
on a smaller chart and insert successively larger supports inside it
between the factors. A fixed positive separation of supports costs
\(O(h^N)\) for every \(N\) by the chord estimate above. Reexpress all
factors there by the chart formula, summing the partition factors
before taking limits. The inserted smooth cutoffs become scalars at a
common center. Only centers in a fixed enlargement of the compact
frequency supports contribute, by \eqref{eq:jump} and the midpoint
Gaussian. A finite covering of the output completes the reduction.
This argument allows the smooth tests to be changed \emph{after} taking
the limsup, without dependence of the surviving constant on their
derivatives.

\section{Simultaneous observations and the critical pair}\label{sec:sites}

\subsection{A common representation}
Fix a free ultrafilter along the chosen sequence. For bounded sequences
of vectors take the ultralimit of their inner products, quotient by
zero limiting norm and complete. Uniformly bounded operator sequences
act on this Hilbert space by the norm inequality, preserving adjoints
and multiplication. Use its closed subspace \(\HH\) on which every
fixed smooth radial cutoff equal to one near \(\lambda\), with compact
support in the regular band, acts as the identity. The vector \(\Omega\)
of the eigenfunctions lies there. Both \(U_h(x)\) and their adjoints
preserve it in the limit, since the commutator of \(P_x\) with such
a cutoff is \(O(h^2)\) and the integrated error is \(O(Th)\). Fixed
smooth tests preserve it by the \(O(h)\) commutator bound. These
statements hold for every bounded sequence of sites \(x=x(h)\).

Write \(U(x)\) for the resulting unitaries on \(\HH\). Choose a real
radial \(0\le\chi\le1\) supported inside the smaller generator band
and equal to one near \(\lambda\). For smooth \(f\) on \(Y\) let
\begin{equation}\label{eq:sites}
 \rho_x(f)=\lim_{\mathcal U} U_h(x)\Op_h(\chi f)U_h(x)^*
                 \big|_{\HH}.
\end{equation}
Here and below this notation denotes the operator of the sequence,
not a weak limit of products. Fixed composition and multiplication
by a smaller radial cutoff show independence of \(\chi\), unitality
and multiplicativity. The fixed norm bound extends the representations
to \(C(Y)\). By \eqref{eq:add},
\begin{align*}
 U(x)U(y)&=U(x+y),& U(x)\Omega&=\Omega,\\
 U(x)\rho_y(f)U(x)^*&=\rho_{x+y}(f),&
 \ex{\rho_x(f)}&=\int f\,d\mu .
\end{align*}
The spectral theorem gives the same covariance for Borel projections.
For a set \(E\) as in Lemma~\ref{lem:leaf} write \(P(x)=\rho_x(\one_E)\),
distinct from the infinitesimal generator \(P_J\).

\begin{proposition}[Pair rule]\label{prop:pair}
Let \(E\) be any increasing union of compact sets satisfying
\eqref{eq:leaf}. At distances bounded strictly below one the entire
representations commute. For moving sites with distance at most one
the projections \(P(x),P(y)\) commute, and at distance one they
are orthogonal. At a fixed distance-one difference the opposite
spectral measure of every unit vector in \(\ran P(x)\), lifted uniformly
to \(Y'\), is invariant under the surviving opposite roots. There
are two at a vertex and one on an open edge.
\end{proposition}
\begin{proof}
Use the common unitaries to translate the pair to \(b,-b\), with
\(\normp b\le1/2\). By Lemma~\ref{lem:transport} the representatives
are within \(o(1)\) in norm of the Weyl operators with symbols
\(\chi(z)f(F_{\pm Tb}y)\). At the center of a packet block write
\(\ell_{ij}\) for the \(ij\) entry of \(g^{-1}dg\) as a linear form
on canonical tangent coordinates. Formula~\eqref{eq:symp} gives
symplectically orthogonal planes for opposite entries, with coefficient
\(z_i-z_j\) on the \(ij,ji\) plane. Thus the only nonzero pairings
between off-diagonal forms are opposite pairings, of absolute value
\(1/|z_i-z_j|\). Diagonal and radial variables form the last two
canonical pairs. All changes of basis and their inverses can be taken
uniformly bounded on finitely many compact coordinate subsets.

For the plus symbol the coefficients in the scaled logarithm are
\[
 r_{ij}(h)=\sqrt h\, e^{T(b_j-b_i)}\le1 .
\]
Pass to the ultrafilter limits of these finitely many coefficients.
For the local calculation one may equivalently use ordinary sequences
converging to the specified values. Pass also to limits of center
coordinates and translated frames on the compact cover. On bounded
scaled balls the initial logarithmic Taylor error is \(O(h)\), hence
\(O(\sqrt h)\) after translation. The plus model is
\[
 \chi(z_*) f\left(\pi\left(y'_+
       \exp\left(\sum_{i\ne j} r_{ij}\ell_{ij}E_{ij}\right)\right)\right)
\]
with limiting data. The minus model uses \(y'_-\) and the opposite
entries with the same \(r_{ij}\). A positive coefficient requires a
gap of \(1/2\) in the limiting \(b\). The entries with that gap go
from a minimum to a maximum of three numbers and thus lie in one
\(U_W\). They commute. If all coefficients vanish, the models are
scalars. Section~\ref{sec:blocks} applied to the commutator gives
commutation of the continuous tests, hence of their spectral projections.
In particular this holds for any uniform strict distance margin. For
fixed smooth tests the commutator estimate in this case holds in
operator norm before restriction to \(\HH\), by recentering with
\eqref{eq:add}.

Otherwise write \(j\) for the number of surviving pairs and select
one of them, indexed by \(a\). Linear symplectic coordinates make the
surviving plus forms positions \(X_i\), and the opposite forms
\(\beta_i\Xi_i\) with \(|\beta_i|\) bounded above and below away
from zero. Weyl quantization is covariant under these linear changes.
For example linear position changes, Fourier exchange of positions
and momenta and multiplication by quadratic phases implement the
corresponding symplectic generators by \eqref{eq:weyl}. These generate
linear symplectic changes by elimination of the position and momentum
blocks \cite[Chapter~11]{Zwo}. Truncation on Schwartz vectors gives
the formula for bounded smooth multipliers. Thus the two models are
a position and a momentum multiplier on \(j\) variables at parameter
one, tensored with identities.

Take a compact \(B\subset E\). For any \(D<\infty\), \(\rho>0\), one
can choose an open neighborhood \(O\) of \(B\) such that any two
visits over \(O\) on a common plus leaf separated by a parameter of norm
at most \(D\) have parameter distance less than \(\rho\). Otherwise
shrinking neighborhoods give, by compactness of \(Y'\) and the parameter
ball, two visits to \(B\) at distance in \([\rho,D]\), violating
\eqref{eq:leaf}. Take a smooth \(0\le f\le1\) supported in \(O\),
equal to one on \(B\).

For a smooth opposite test \(g\), lift to \(Y'\) and convolve along the
surviving minus subgroup with a product of even Schwartz probability
densities of width \(1/R\) having compact Fourier support. In one
dimension take the normalized squared absolute value of the inverse
Fourier transform of a nonzero even smooth compactly supported function,
then dilate. The product is invariant under the sign changes from \(M\),
so \(g_R\) descends to \(Y\). Differentiating right translations in frame
coordinates costs only polynomial growth by unipotence. The convolution
is therefore smooth. It tends uniformly to \(g\) by compactness and
concentration at zero, and on each minus orbit its distributional
Fourier support is contained in a ball of radius \(C R\).

Let \(D_w g_R\) denote the average of the two translates by
\(\pm w\) along the selected minus entry. This too descends to \(Y\).
Consider the word
\[
 \rho_b(f)\rho_{-b}(g_R-D_w g_R)\rho_b(f).
\]
In a model write \(B_1\) for the exterior position multiplier and \(C_1\)
for the momentum multiplier of \(g_R\). The kernel of \(C_1\) in active
positions is supported where \(|X-X'|\le C'R\), by the Fourier support
and the nonzero dilations \(r_i\beta_i\). On the supports of both
exterior factors the plus leaf difference is
\((r_i(X_i-X_i'))_i\). Choose \(D\) larger than its possible norm for
these kernel pairs. The neighborhood property forces
\(|X_a-X'_a|\le \rho/r_a\). The constants may depend on the limiting
positive \(r_i\) but are uniform over centers.

Translation of the momentum argument by \(w\) in the orbit parameter
is conjugation by a modulation \(e^{\pm i w X_a/(r_a\beta_a)}\).
To estimate its effect on \(B_1 C_1 B_1\), partition \(X_a\) into
intervals of length \(\rho\). Each row and column interacts with only
\(O(1+1/r_a)\) intervals by the support bound. On any interacting pair
the modulation differs from the same unit scalar by \(O(|w|\rho)\).
Replacing both modulations by that scalar and its conjugate gives
a block error at most \(C |w|\rho\|g_R\|_\infty\). The row and column
bound proves the same norm estimate for the whole word. This proof
uses kernel support only, so distributional kernels cause no loss.

Section~\ref{sec:blocks} now gives this bound up to a uniform factor
in the limiting representation. Keep \(R,w\) fixed, let \(\rho\downarrow0\)
and take \(O\) inside neighborhoods decreasing to \(B\). Bounded
pointwise convergence gives strong convergence of the two exterior
factors to \(\rho_b(\one_B)\) by the spectral theorem. Exhaust \(E\)
by compact sets and then let \(R\to\infty\). We obtain
\begin{equation}\label{eq:compression}
 P(b)\rho_{-b}(g-D_wg)P(b)=0 .
\end{equation}

For a unit vector in \(\ran P(b)\) lift its opposite spectral measure
uniformly over \(M\). The average of the two translates of the lifted
measure is \(M\)-invariant, since signs merely interchange the two
parameters. It has the same projection by \eqref{eq:compression} and
therefore equals the lift. For every continuous test on \(Y'\) the
integrals against translates at \(nw\), \(n\in\Z\), form a bounded
sequence with zero second differences. Its first differences are
constant and hence zero. This gives invariance for each \(w\), and
repeating for every surviving coordinate gives the full asserted
invariance. Integration over any nondegenerate interval in one such
root now gives zero mass to \(\pi^{-1}E\) by \eqref{eq:leaf}. Thus
\(P(-b)P(b)=0\). At distance exactly one at least one coefficient
is one along the ultrafilter, because the list of roots is finite.
The scalar and positive-coefficient cases exhaust all moving pairs.
\end{proof}

\subsection{A slowly growing physical displacement}\label{sec:slow}
There is also a conclusion on the original vector for unfiltered
events. There are \(L_h\to\infty\), \(L_h/T\to0\), such that for
every moving \(\normp w\le L_h/T\) and bounded moving \(x\),
\begin{equation}\label{eq:slow}
 P(x+w)\Omega=P(x)\Omega .
\end{equation}
Indeed \(\one_E\) is invariant in \(L^2(\mu)\) for every fixed physical
translation, since the two mutually singular parts are invariant.
Choose smooth \(f_n\) with \(L^2(\mu)\) error at most \(1/n\).
Then \(\|f_n\circ F_J-f_n\|_{L^2(\mu)}\le2/n\) for all \(J\).
For each fixed integer \(M_0\) the same upper bound up to \(o(1)\)
holds for the difference of the site representatives at \(J/T\) and
zero on \(\psi_h\), for \(n\le M_0\), uniformly on
\(\normp J\le M_0\). This follows by fixed-time transport and composition
for the squared norm, passing to a converging \(J\) in this compact
set if uniformity fails. Pick increasing sequence indices beyond which
all these errors are at most \(1/M_0\) and \(M_0\le\sqrt T\).
Let \(L_h\) be the last attained integer level, taking the indices
strictly increasing. For each fixed \(n\) the two limiting projections
on \(\Omega\) differ by at most \(4/n\), including both approximation
errors. Let \(n\to\infty\) and use covariance.

In particular suppose two finite commuting products within sets of
diameter uniformly below one each require a low event and the two
required sites have physical separation in \([T,T+L_h]\). Move the
second required site towards the first until the separation is \(T\).
Its new projection commutes with every factor of its own set by the
strict diameter margin. By \eqref{eq:slow} it fixes that product vector
on \(\Omega\). The first required projection fixes the other vector,
so the two vectors are orthogonal by Proposition~\ref{prop:pair}.
One can impose finitely many such requirements, since the perturbations
are \(o(1)\) in site coordinates. Equation~\eqref{eq:slow} asserts
equality on \(\Omega\) only and gives no prescribed rate for \(L_h\).

\section{Two integer grids and interpolation}\label{sec:grid}

For this section and the comparison of tiles we take the direct sum
of the twelve systems reindexed by the linear symmetries of the unit
hexagon, with vector components \(\Omega/\sqrt{12}\). The covariance
unitaries in a summand are reindexed in the same way. This preserves
\(p\), and makes all binary laws invariant under translation and these
symmetries. No invariance of an individual eigenfunction under such
a symmetry is required. In a set of sites of diameter at most one,
Proposition~\ref{prop:pair} supplies commuting projections. Their joint
law gives a random subset, called the mask, consisting of the sites
at which \(P(x)=1\), called low sites. The others are high. No pair
of low sites is at distance one. We compare marginal laws on overlaps,
including both the high and low requirements. The entire union of
two domains being compared need not carry a joint law.

For an integer \(n\ge1\) put \(B_n=\{x\in\Z^2:\normp x\le n\}\), with
site coordinates obtained by division by \(2n\). Use cells and tiles
\begin{align*}
 \cA_n&=\{(i,j,k)\in\Z^3:-2n\le i,j,k<2n,\quad k-i-j\in\{0,1\}\},\\
 C_n(i,j,k)&=\{(x,y)\in\Z^2:i-n<x\le i+n,\quad j-n<y\le j+n,\\
 &\hspace{46mm} k-n<x+y\le k+n\}.
\end{align*}
The trace list \(\cT_n\) is the set of distinct \(C_n(A_0)\cap B_n\)
for \(A_0\in\cA_n\). Write
\[
 \ve=\tfrac14-p,\qquad K_1=11400000,\qquad K_2=205000000.
\]

\begin{proposition}\label{prop:grids}
We have \(\ve\ge0\). The probability of a mask outside the trace list
is at most \(112\ve\) on \(B_2\) and \(K_1\ve\) on \(B_4\).
For any vertex \(W\) the joint probability that
\[
 -W/8,\quad 0,\quad W/8,\quad 2W/8
 \quad\text{are low and}\quad rW\ \text{is high}
\]
is at most \(K_2\ve\) for \(0<r<1/8\). This holds for arbitrary common
translations and for parameters and translations varying with \(h\)
within these ranges and a bounded set of sites.
\end{proposition}

\subsection{The cubic inequality}
Here and below we give finite proofs by exhaustive integer operations.
We specify the data, loop ranges and tests, including the order whenever
it affects the result. The accompanying program \texttt{verify.py}
implements these enumerations.

Let \(\mathcal G\) have columns \(V_i,V_{i+j}\) for the cyclic list
\(\cV\) starting at \((1,0)\), first \(j=1\), then \(j=-1\), for each
\(i\). These twelve matrices permute the vertices. List subsets of
\(B_2\) with no pair at integer distance four by the following recursion.
Start with the list consisting of the empty set. Visit the points in
lexicographic order, appending \(Z\cup\{x\}\) for each mask \(Z\)
on the previous list with \(\normp{x-y}\ne4\) for all \(y\in Z\).
The two possibilities for the last point prove by induction that
every allowed mask occurs once. There are \(18816\) masks.

For each nonempty allowed \(S\) of size at most three let \(o(S)\)
be the least sorted tuple among \(gS\), \(g\in\mathcal G\), in
lexicographic order with proper prefixes first. For the 87 distinct
\(o(S)\) in increasing order use the following integers \(a_{o(S)}\),
read by rows.
\begin{center}
\begin{minipage}{0.96\linewidth}
\footnotesize
\begin{verbatim}
-28  21 -22  -7   2   9  -8 -16   4   1   6  -6   2   8  29
  7   7   5   4 -16   1   1   5  -2   0 -16   5  -3  -1   3   2  -3   0
 22  -1  -1   0  -1 -15   5  -2 -14  -3   0 -15 -21  19  -4  -4
  4   2  -1  -1 -11  -3   6   0  -2   1   1   0  -2  -9  -1  -5   4
 -2  -3  -2  -4   1  15   0  -8  -2  26  -1  -4  -1  -4  -3  -5
 10  15   3   8  26
\end{verbatim}
\end{minipage}
\end{center}
Put \(d(Z)=28+\sum_{S\subseteq Z,\,1\le |S|\le3}a_{o(S)}\).
For reproducibility the full sign and cancellation checks are as follows.
For each \(S\) used above, sort \(gS\), subtract its first point from
every point and minimize the resulting tuple over \(g\). Call the key
\(k(S)\). Start integer counters at zero and increment the counter at
\(k(S)\) by \(a_{o(S)}\) once for each \(S\). For the sign check start
at 28 for each allowed \(Z\) and add the coefficients of the increasing
subtuples of lengths one through three of its sorted list. Comparing
against the distinct traces gives
\[
\begin{array}{c|rr}
 & Z\in\cT_2 & Z\notin\cT_2\\ \hline
 \#\{d=0\} &72&0\\
 \#\{d\ge1\}&0&18744\\
 \#\{d<0\}&0&0
\end{array}
\qquad
\begin{array}{c|r}
 \text{counter}&\text{value}\\ \hline
 ((0,0),)&-112\\
 \text{each key of length two}&0\\
 \text{each key of length three}&0
\end{array}
\]
Equal keys give identical inclusion probabilities by the two symmetries
of the laws. Thus \(\mathbb E d=28-112p=112\ve\). Nonnegativity and
the bound for \(B_2\) follow together.

\subsection{Comparisons of restrictions}\label{sec:transfer}
Say a list has loss \(B\) if the probability of its complement is at
most \(B\ve\). On disjoint parts take unions of masks from the two lists,
discarding forbidden pairs. This costs the sum of the losses by the
union bound. A second operation compares with a list in another domain
by intersecting with the common subset. Keep precisely the current
masks whose restriction occurs there. The mass removed is at most
the loss of the other list times \(\ve\), by equality of the marginal
laws. A comparison removing no masks costs nothing.

For repeated comparisons inside a domain \(S\) use the following
stronger accounting. For a partial isometry \(x\mapsto gx+w\) of \(S\)
into itself let \(L_j(Z)\) be the source restriction and \(R_j(Z)\)
the image restriction pulled back to the source. For integer functions
\(f_j\ge0\) on these masks put
\[
 D(Z)=\sum_j\big(f_j(L_j(Z))-f_j(R_j(Z))\big),\qquad
 C_*=\sum_j\max f_j,\qquad U_*=100000 .
\]
Equal marginal laws give \(\mathbb E D=0\), and \(D\ge-C_*\) on all
masks. If on a list of loss \(B\) one verifies \(D\ge U_*\one_{\mathcal B}\)
for a bad event \(\mathcal B\), then the intersection of that event
with the list has probability at most \(C_* B\ve/U_*\). Adding the
complement gives
\begin{equation}\label{eq:transfer}
 \Pr(\mathcal B)\le(1+C_*/U_*)B\ve .
\end{equation}

Here is an explicit algorithm for the functions in all three uses of
\eqref{eq:transfer}. In encoded units let \(m\) be the scale in the
table below. Use \(g\in\mathcal G\), \(w\in S\) with \(\normp w\le3m\),
and the entire source \(S_j=\{x\in S:gx+w\in S\}\) whenever
\(100|S_j|\ge43|S|\). Use increasing sorted tuples to index the initial
list, deleting duplicates. In a pass, with current list \(\mathcal L\),
form for each \(Z\in\mathcal L\)
\[
 I(Z)=\{j:L_j(Z)\notin\{R_j(Z'):Z'\in\mathcal L\}\}.
\]
Store the masks with nonempty \(I(Z)\) together with their index sets
and remove them simultaneously. After the indicated passes initialize
all \(f_j\) to zero, using the same alphabet of subsets of \(S_j\)
for both restrictions. Traverse the stored passes in reverse and
each pass in increasing order of \((|I(Z)|,\text{index of }Z)\).
Compute \(d=U_*\one_{\mathcal B}(Z)-D(Z)\). If \(d>0\), choose the
least nonnegative integer \(a\) with
\[
 \sum_{j\in I(Z)}\max(0,a-f_j(L_j(Z)))\ge d .
\]
It lies between zero and \(d+\max_{j\in I(Z)} f_j(L_j(Z))\).
Replace each indicated value by its maximum with \(a\). All unmentioned
entries stay zero. Finally recompute \(D(Z)-U_*\one_{\mathcal B}(Z)\)
for \emph{every} initial mask, and sum the largest entries of the
functions to get \(C_*\). Thus the proof checks the final inequalities
independently of how the functions were found.

\subsection{Encoded grids and the enumeration}
Write \(e=(1,0)\). In grid units form a pair of domains
\[
 S_0=B_n,\qquad S_1=(B_n+t e)\cap\{x:\normp x\le n\},\qquad 0<t<1.
\]
Encode \(x+\epsilon t e\) by \(m x+\epsilon e\) for \(x\in\Z^2\),
\(\epsilon=0,1\), taking \((n,m)=(2,5),(4,12)\).
Thus the second domain is computed by testing \(\normp{mx+e}\le mn\).
Exact forbidden distances use \(2nm\). Each coordinate and the sum of
the coordinates in a difference have integer intercept and slope
\(0,1\) or \(-1\). Comparisons with an integral endpoint cannot change
in the open interval. In particular all domain and edge tests are
valid for every \(t\). For an encoded equality \(gx+w=y\) the
difference of the tag terms has components bounded by three, whereas
the integral part is a multiple of \(m>3\). Hence both parts vanish
separately. This also proves that every partial identification used
above persists for all \(t\). Extra coincidences at specific values
may be ignored, since only the listed restrictions are used.

The three enumerations below use the following precise rules. In all
unions of two lists loop over all pairs of masks and keep their union
if every cross-distance differs from the forbidden value. For a
comparison using a placement \(A\) of a source domain \(S'\) with
list \(\mathcal L'\), let \(D=S\cap A(S')\) in the current domain.
When \(|D|\ge20\) keep a candidate \(Z\) exactly if
\(Z\cap D\in\{A(Z')\cap D:Z'\in\mathcal L'\}\). Charge a comparison
only when it removes a mask. In the first two uses of the integer
functions the bad event on the initial list consists of all deletions.
In the third it is the specified row failure alone.

\begin{enumerate}
\item For \((2,5)\) take the two trace lists \(\cT_2\), restricting
the shifted one to \(S_1\). The two domains together have 33 points.
The union operation gives 2568 candidates of loss 224. Use five passes.
Denote the surviving 336 masks by \(\mathcal L_*\).
\item Build \(B_4\) in ordinary eighth units, in parity classes with
representatives \(w=(0,0),(1,0),(0,1),(-1,1)\) in that order.
For each class take the distinct restrictions of \(w+2Z\),
\(Z\in\cT_2\), to the class. Indeed each point \(x\) of the class
has \((x-w)/2\in B_2\), since \(x-w\) has even entries and norm at
most five. Adjoin each class to the already processed ones, starting
with the empty mask. Compare on the processed domain with
\(\mathcal L_*\) under the maps
\[
 5x+\epsilon e\longmapsto u+g(2x+\epsilon e),
 \qquad u\in\{0\}\cup\cV,\quad g\in\mathcal G .
\]
Here \(u\) runs first through the origin, then through the cyclic list,
with the inner loop over \(g\) in the order above. This substitutes
\(t=1/2\) in the coarse grid. The successive pairs of candidate count
and charged comparisons are
\((72,0),(336,1),(590,4),(516,7)\).
Apply one pass on \(B_4\), with \(m=2\) for the translation cutoff.
The survivors coincide as a set with \(\cT_4\).
\item For \((4,12)\) take two copies of \(\cT_4\), restricting the
shifted one as before. There are 45344 candidates before comparison.
For each encoded \(w\) in the combined domain in increasing order of
\((\normp w,w)\), and then \(\sigma=1,-1\), put
\(r=w_1\bmod 12\in\{0,1\}\). Use \(\mathcal L_*\) under
\[
 \begin{gathered}
 5x+\epsilon e\longmapsto w+24\sigma x+\epsilon d_\sigma e,\\
 d_\sigma\equiv1-2r\pmod{24},\qquad 0<\sigma d_\sigma<24 .
 \end{gathered}
\]
In actual eighth coordinates this is the placement with base \(w\)
decoded at \(t\), dilation \(2\sigma\), and coarse shift \(t/2\) if
\((1-2r)\sigma=1\), \(1-t/2\) otherwise. This follows by substituting
the two possible tags into the congruence, or by checking both
endpoints of the affine identity. The entire truncated source is
transformed. Seven comparisons are charged. Use two passes with
bad event
\(\{-12e,0,12e,24e\}\subset Z,\ e\notin Z\)
in encoded coordinates. No survivor satisfies this event.
\end{enumerate}

For clarity the recomputations for \eqref{eq:transfer} are collected
below. The last column counts initial masks with a negative final
difference \(D-U_*\one_{\mathcal B}\).
\[
\begin{array}{c|r|r|l|r|r}
 m &\text{initial}&\text{maps}&\text{successive sizes}&C_*&\text{failures}\\ \hline
 5 &2568&72&1132,788,458,398,336&71688500&0\\
 2 &516&660&288&450360&0\\
 12&2801&224&1921,1704&738392&0
\end{array}
\]
In particular, writing \(B_*,B_4',B_{\rm row}\) for the successive
loss constants gives
\begin{align*}
 B_*&=224(1+71688500/U_*)=4020156/25,\\
 B_4'&=(448+12 B_*)(1+450360/U_*)=165978504412/15625<K_1,\\
 B_{\mathrm{row}}&=(2B_4'+7B_*)(1+738392/U_*)\\
              &=9157996626390969/48828125<K_2 .
\end{align*}
The final tagged point in site coordinates is \((t/8)e\).
Translation and the symmetries give every row in the proposition.
All equalities used for the moving grid hold at each \(h\), and the
pair rule holds for the corresponding sequences. This proves
Proposition~\ref{prop:grids} without conditioning on the four lows.

\section{Returns along a neutral root}\label{sec:returns}

Fix a signed root \(\alpha(t)=t_j-t_i\), let
\(N(u)=I+uE_{ij}\), and choose either unit wall \(W\in\ker\alpha\).
Then \(\exp(rW)\) commutes with \(N(u)\). For the splitting into
the \(i,j\) block and the remaining coordinate, the four entries
between blocks have rates \(1\) or \(-1\) under the wall flow.
We use both ends of a wall segment to control all four entries.

A \emph{record} of radius \(a\) is a set \(S\subset Y\) such that
\(\diam F_{rW}S\le\rho\) for \(-aT\le r\le aT\). We allow a bounded
amount of physical time to be omitted at either end. Constants can
depend on that bound. The number \(\rho>0\) will be fixed sufficiently
small, uniformly over the choices of roots and walls.

\begin{lemma}[Length of returns]\label{lem:returns}
If \(0<3k<2a\), then for every \(y'\in Y'\), interval \(I\) of length
at most \(h^{-k}\) and single record \(S\),
\begin{equation}\label{eq:length}
 \left|\{x\in I:\pi(y'N(x))\in S\}\right|\le C(1+T)^3 .
\end{equation}
Here length may be taken to be outer Lebesgue measure.
\end{lemma}

\begin{proof}
Suppose \(x_0\) is a visit and \(y'=\Gamma g\). Write \(g_0=gN(x_0)\).
At every other visit choose \(\gamma_x\in\Gamma\), \(m_x\in M\) so that
\[
 \gamma_x gN(x)=g_0 C_x,\qquad C_x=\exp Z_x\,m_x,\qquad
 \|Z_x\|\le C\rho .
\]
Indeed, right exponential coordinates on the compact frame bundle have
a uniform injectivity radius. The finite action of \(M\) is free by
torsion-freeness of \(\Gamma\), so the sign sheets are uniformly
separated. These facts give uniform relative coordinates downstairs.
The same labels \(\gamma_x,m_x\) apply throughout the segment. To
see this, follow \(\Ad(\exp(-rW))Z_x\) in the chart. Until the first
exit its norm is at most \(C\rho\), by uniqueness of the small
relative coordinates and the record condition. Choose \(C\rho\) less
than half the chart radius. Continuity rules out a first exit in
either direction. We used that \(m_x\) commutes with \(\exp(rW)\).
At the two endpoints we find that every entry of \(Z_x\) between
blocks is \(O(h^a)\). The exponential of a block diagonal matrix is
block diagonal, so smoothness gives the same bounds for \(C_x\).
All these matrices and their inverses lie in a compact set, and their
diagonal blocks are uniformly invertible by smallness of \(\rho\).

In particular \(g_0^{-1}\gamma_x g_0=C_xN(x_0-x)\). For two visits
write the corresponding matrices as \(B=C N(u)\), \(D=E N(v)\)
with \(|u|,|v|\le h^{-k}\). The saving in the degree of the determinant
is essential. Put \(L=(BD)^{-1}DB\). Since \(\det L=1\), the sum
of its principal minors of order two is \(\tr(L^{-1})\), giving
\begin{equation}\label{eq:det}
 \det(BD-DB)=\det(I-L)=\tr(L^{-1})-\tr(L).
\end{equation}
In the trace of \(D^{-1}B^{-1}DB\), move the last \(N(u)\) to the
front. The identity \(N(u)N(-v)=N(u-v)\) gives
\[
 \tr L=\tr\big(N(u-v) E^{-1} N(-u) C^{-1} E N(v) C\big).
\]
The inverse trace has the same formula with \(B,D\) exchanged.
Both polynomials have total degree at most three in \(u,v\).

For block diagonal \(C,E\) the difference of traces vanishes. The
one-dimensional block of \(L\) is one and its other block has
determinant one, so the latter and its inverse have equal trace.
This argument works for invertible blocks even when \(\det C,\det E\)
are not separately one. Thus we may vary the off-block entries freely
near the block diagonal parts. Conjugating \(C,E\) simultaneously
by the matrix of signs equal to \(-1\) on the two-dimensional block
and \(1\) on the other commutes with \(N\) and reverses all off-block
entries. Every coefficient of the trace difference is even under this
joint reversal. Its value and all its first derivatives in those
entries vanish when they are zero. The inverse matrices have bounded
derivatives on a uniform neighborhood of the block diagonal parts.
Taylor's formula therefore bounds every coefficient by \(O(h^{2a})\).
In the original coordinates this proves
\begin{equation}\label{eq:smallnorm}
 |\det(\gamma_x\gamma_y-\gamma_y\gamma_x)|
 \le C h^{2a}(1+h^{-k})^3=O(h^{2a-3k})=o(1).
\end{equation}

For an element of the order, left multiplication preserves an integral
lattice. Over a splitting field it acts on each of three columns by
the split matrix. Its characteristic polynomial is the cube of the
reduced characteristic polynomial. The latter has rational coefficients
and its roots are algebraic integers by the former, so its coefficients
are integers. In particular the determinant here is an integer.
The difference of products in \eqref{eq:smallnorm} belongs to the order.
Its vanishing reduced norm implies that the difference itself is zero
in the division algebra. Thus the return labels commute pairwise.

All labels are semisimple by separability, including the scalar case.
They admit a common eigenbasis over \(\C\), by successively decomposing
invariant eigenspaces. The bounds for \(C_xN(x_0-x)\) and its inverse
place the logarithms of all three eigenvalue moduli in a box of side
\(O(1+T)\). Cover it by \(O((1+T)^3)\) unit cubes. In each nonempty
cube divide by one representative. These quotients still belong to
\(\Gamma\) and have all eigenvalue moduli in \([e^{-1},e]\).
The integer coefficients of their reduced characteristic polynomials
are bounded by the elementary symmetric sums of these bounds. Only
a bounded number of ordered eigenvalue triples are possible. Each
determines the quotient in the common basis, uniformly in the
conditioning of that basis. Finally, if two parameters have the same
label then \(N(x'-x)=C_x^{-1}C_{x'}\), so their difference is bounded.
An interval of bounded length for each distinct label proves
\eqref{eq:length}.
\end{proof}

\subsection{Covering the selected trajectories}\label{sec:coding}

We construct smooth tests whose small averages select a controlled
number of records. Let \(\tau>0\) and \(\zeta>0\). For every sufficiently
large fixed integer \(m_0\) we can choose \(f\in C^\infty(Y,[0,1])\)
with
\begin{equation}\label{eq:cheap}
 \int_E f\,d\mu<\zeta,\qquad
 \{f<1\}\subseteq\bigcup_{i=1}^{N_0} S_i,\qquad
 N_0\le e^{\tau m_0},
\end{equation}
where \(\diam F_{rW} S_i\le\rho\) at every real time \(0\le r\le m_0\).
Indeed, choose a finite partition of sufficiently small
mesh that pairs in one atom stay within \(\rho/2\) for the next unit
of time, by uniform continuity. For \(\mu_0\) the information
\(-\log\mu_0(A)\) of the length-\(m_0\) name \(A\) has mean \(o(m_0)\).
Discard names of mass less than \(e^{-\tau m_0}\). Their total mass is
at most the mean information divided by \(\tau m_0\), which tends to
zero. The retained names have the required count. Take compact subsets
of their atoms losing arbitrarily little additional mass, then open
enlargements with trajectory diameter below \(\rho\) by compactness
of the time interval. A smooth function zero on the compact union
and one off the open enlargements gives \eqref{eq:cheap}, since
\(\mu|_E=p\mu_0\).

For a finite union of periodic flats \(F\) there is another version
with \(f|_F=0\) in place of the integral condition. On each compact
orbit the action is translation on a torus, so a fixed finite cover by
sets small in a translation-invariant metric suffices for every
\(m_0\), before open enlargement in \(Y\).

For later use let \(d_{m_0}\) denote the maximum distance along the
block. A \(d_{m_0}\)-ball of small fixed radius \(\rho_1\) has Haar
mass between \(c(\rho_1)e^{-2m_0}\) and \(C(\rho_1)e^{-2m_0}\).
For the lower bound, at its center take a logarithmic box of side
\(c\rho_1 e^{-m_0}\) in the two expanding entries and \(c\rho_1\)
in the other six coordinates. The conjugation formula puts the box
in the ball for a uniform small \(c\). For the upper bound, the
continuation argument of Lemma~\ref{lem:returns} bounds the same
coordinates at the two endpoints by the corresponding multiples
with a larger constant. Haar densities in these charts are uniformly
bounded above and below. Using a maximal \(\rho/2\)-separated family,
the disjoint balls of radius \(\rho/4\) give a cover of \(Y\) by at
most \(e^{(2+\tau)m_0}\) sets of trajectory diameter at most \(\rho\)
for large \(m_0\). The upper bound also shows that \(m(f)\) in
\eqref{eq:cheap} can be arbitrarily close to one, by using
\(\tau<2\) or a smaller exponent in that construction.

For \(0<a<1/2\) put
\[
 n=\lfloor 2aT/m_0\rfloor,\qquad r_j=-aT+jm_0,\qquad
 D_h(y)=\frac1n\sum_{j=0}^{n-1}f(F_{r_j W}y).
\]
We take \(h\) small enough that \(n>0\). Fix \(0<\theta<\theta'<1\)
and \(G_0\in C^\infty(\R,[0,1])\) equal to one on \((-\infty,\theta]\)
and zero on \([\theta',\infty)\). Write \(g_h=G_0(D_h)\). At a point
where \(g_h\ne0\), fewer than \(\theta'n\) starts have \(f=1\).
Choose their locations in at most \(2^n\) ways, using the full cover
for those blocks and the small cover for the rest. Intersect the
pullbacks of the chosen sets. Each intersection is a record, missing
less than \(m_0\) at the right end. Taking \((\log 2)/m_0\le\tau\)
bounds the number by
\begin{equation}
 2^n e^{\tau m_0n}e^{(2+\tau)m_0\theta'n}\le h^{-\kappa}
 \quad\text{whenever}\quad
 \kappa\ge 2a\big(2\tau+(2+\tau)\theta'\big).
 \label{eq:code}
\end{equation}

At zero, \(\Op_h(\chi D_h)\) represents a positive contraction \(D(0)\)
on \(\HH\). The subcritical products of Lemma~\ref{lem:transport}
show that it commutes there with the fixed radial cutoffs, and that
\(\Op_h(\chi g_h)\) represents \(G_0(D(0))\). For the last assertion
use polynomial approximation on \([0,1]\), replacing powers of \(\chi\)
by one on \(\HH\). The supremum estimate controls the approximation
error for each fixed polynomial. Define \(D(t)=U(t)D(0)U(t)^*\)
and use the same convention for its continuous functions. More
explicitly, \(D(t)\) is represented on \(\HH\) by
\begin{equation}\label{eq:average}
 \frac1n\sum_{j=0}^{n-1}
 U_h(t+r_j W/T)\Op_h(\chi f)U_h(t+r_j W/T)^* .
\end{equation}
This follows by transporting each summand first at zero, with uniform
derivative exponent \(a<1/2\), then applying \eqref{eq:add}. A growing
average in this notation is taken before the Hilbert space limit.

\section{Exclusion beyond critical separation}\label{sec:long}

At separation greater than one, recentering leaves at least one
root past half time. The contribution of this root can still be
estimated on a single canonical plane. The other variables must be
localized more finely, since their variation also includes the
motion during a record.

\begin{theorem}[Selected records]\label{thm:window}
Suppose that the centers \(t_+,t_-\) have
\(\alpha(t_+-t_-)=1+b\), and the other two absolute root gaps of
\(t_+-t_-\) are at most \(H\). At each center use a record test of
Section~\ref{sec:coding}, neutral for \(\alpha\), of radius \(a\)
with at most \(h^{-\kappa}\) covering records. The two tests and
orientations of the neutral wall may differ. Write \(\delta=b/2\)
and \(\ell=\delta+\eta\). Suppose
\begin{equation}\label{eq:window}
 \begin{gathered}
  0<b<1/4,\qquad 0<a<1/2,\qquad \eta>0,\qquad
  \delta+2\ell<1/2,\\
  H/2+a+\eta<1/2,\qquad 0<k<b+2\eta,\qquad 3k<2a,\\
  0<\kappa<k-\delta-2\eta .
 \end{gathered}
\end{equation}
Then, with \(D_\pm\) denoting the two averages at their centers,
\[
 G_{0,+}(D_+)G_{0,-}(D_-)=0,\qquad
 \one_{[0,\theta_+]}(D_+)\one_{[0,\theta_-]}(D_-)=0 .
\]
For balanced gaps \(H=(1+b)/2\) the exclusion is available for every
\(0<b<1/4\) with sufficiently small coding exponent.
\end{theorem}

We prove the theorem in the following steps. By \eqref{eq:add} translate
the centers to \(\pm v\), \(2v=t_+-t_-\). Put
\[
 \sigma=\tfrac12+\delta,\qquad \gamma=H/2+a,\qquad
 L=h^{-\ell},\qquad J=h^{-\eta}.
\]
Here \(J\) is a scalar length in scaled phase coordinates. In particular
\(1\ll J\le L\), \(2-3\sigma=1/2-3\delta>0\) and
\(h^{1-\sigma}L^2=o(1)\).

\subsection{A norm bound in one canonical plane}\label{sec:plane}
Write scaled linear canonical coordinates as \((x,\xi,w)\), with
\(w\) the remaining four position and four momentum coordinates.
Assume a symbol \(d\) is supported in \(|\xi|\le C L\) and satisfies
\begin{equation}\label{eq:slice}
 \big|(L\partial_\xi)^j\partial_w^\beta d\big|\le C_{j,\beta}B
 \qquad(j\ge0,\ \beta\in\mathbb N_0^8).
\end{equation}
Then \(\|\Op_1(d)\|\le C' B\), independently of derivatives in \(x\).
In fact for each \(x,\xi\) quantize the \(w\)-variables. By
\eqref{eq:jump} with \(\delta=0\) in dimension four the resulting
operator \(A(x,\xi)\) and its first two \(\xi\)-derivatives have norms
at most \(C B L^{-j}\) for derivative order \(j=0,1,2\). The full
kernel in the first position is
\[
 \frac1{2\pi}\int e^{i(x-x')\xi}
        A((x+x')/2,\xi)\,d\xi .
\]
The support bound and two integrations by parts give a norm majorant
\(C B L(1+L|x-x'|)^{-2}\). Its row and column integrals are \(O(B)\),
proving the assertion. The bound is unchanged by translations and
uniformly bounded linear canonical changes of coordinates with
bounded inverses.

Here is the precise localization procedure. Suppose that the global
scaled derivatives of order \(j\) cost at most \(C_j B h^{-\delta j}\).
By \eqref{eq:jump}, deleting jumps longer than \(L\) costs at most
\[
 C_N B h^{-\delta N}L^{10-N}
    =C_N B h^{(\ell-\delta)N-10\ell}.
\]
This is \(O(Bh^M)\) for every prescribed \(M\), by increasing \(N\).
Between nearby cubes of side \(L\), cut a symbol off smoothly in
an enlarged ball of radius \(C L\) about a common center. The cutoff
is one on a neighborhood of all relevant midpoints with margin \(L\).
By the Gaussian formula the block kernel changes by \(O(B e^{-cL^2})\),
which absorbs the polynomial block volume. The cutoff itself satisfies
\eqref{eq:slice} with \(B=1\). Thus bounds as in \eqref{eq:slice} on
all these enlarged balls give a global \(O(B)\) norm by the bounded
number of blocks per row and column. The coordinates can vary from
one ball to the next.

For products one first uses this argument to bound each factor.
One can then remove long jumps in the individual factors and restrict
all intermediate packet variables to a fixed enlargement of the
outer cubes, as in Section~\ref{sec:blocks}. On any such calculation,
an \(o(1)\) block difference for one factor gives an \(o(1)\) product
difference by telescoping, since the other factors are bounded. For
models satisfying the same jump bounds one then removes the internal
restrictions, leaving only the two outside projections on packet
space. These operations use only a bounded number of neighboring cubes.
In particular, an estimate of type \eqref{eq:slice} for a localized
difference may use a different fast coordinate for each factor.

\subsection{Derivative bounds on the larger balls}\label{sec:derivatives}
Consider the path on the plus side. The times of the individual
fixed functions in the transported symbol \(\chi(g_h\circ F_{\lambda' T v})\)
are
\[
 J_j=\lambda' T v+r_jW,\qquad 0\le\lambda'\le1 .
\]
Here \(r_j\) indexes the block starts, independently of the matrix
indices. Neutrality gives expansion at most \(h^{-\sigma}\) on the
entry of \(\alpha\), and at most one on its opposite. The other
entries expand by at most \(h^{-\gamma}\). The minus path has the
same estimates with the two distinguished entries interchanged.
Consequently the global scaled derivative bounds above hold with
\(B=1\). We need more information in tangent directions to the first
coordinate.

At the center of a ball of radius \(C L\) choose
\(x=\ell_{ij}\), \(\xi=\ell_{ji}/\beta\), where \(\beta\) is their
signed symplectic pairing, and choose \(w\) in the symplectic
complement as in Proposition~\ref{prop:pair}. Thus the other entry
forms vanish on the \((x,\xi)\)-plane. On the minus path exchange
position and momentum, with the sign and the bounded factors required
by the symplectic pairing. Keep these linear coordinates fixed on
the ball. We claim uniform bounds for arbitrary fixed products of
the derivatives
\begin{equation}\label{eq:weights}
 h^\delta\partial_x,\qquad L\partial_\xi,\qquad J\partial_{w_i}
\end{equation}
on the plus path, and the corresponding derivatives on the minus path.

At any point of the ball factor a sufficiently small relative
displacement of its frame as
\begin{equation}\label{eq:factor}
 N(q)\exp Z',\qquad Z'_{ij}=0 .
\end{equation}
This is a smooth chart by its invertible differential at zero.
Use radial coordinates also. At the original center the differential
of \(q\) on a scaled increment is \(\sqrt h\,x\). After removing
\(\sqrt h\), every frame differential at another point differs from
the center differential by \(O(\sqrt h L)\). All higher derivatives
in ordinary coordinates are bounded, uniformly in the choice of the
base point, by compactness and the fixed chart margins. Translation
conjugates each factor in \eqref{eq:factor} separately. We evaluate
derivatives in these recentered coordinates at zero displacement.

The principal differential in the distinguished entry costs at most
\(\sqrt h\,h^\delta h^{-\sigma}=1\). The opposite entry costs at
most \(C\sqrt h L\). The other entries have only \(w\)-differentials
at the center, giving \(O(h^{1/2-\gamma}J)\). The unchanged radial
and diagonal coordinates cost at most \(C\sqrt h L\). The change
in all these differentials costs \(O(h^{1-\sigma}L^2)\), using the
largest expansion and the largest weight in \eqref{eq:weights}.
A derivative of order \(n'\ge2\) of a transported displacement costs
at most \(C_{n'}h^{-\sigma}(\sqrt h L)^{n'}\). The last bound tends
to zero since it does so at \(n'=2\) and \(\sqrt h L\to0\).
All the bounds except the first tend to zero by \eqref{eq:window}.
The chain rule at the transported frames now proves the claim for
each fixed test. Normalized averages and composition with \(G_0\)
preserve it, since at each derivative order the chain rule uses
only a fixed number of products of derivatives of averages.

These statements hold also after applying any fixed number of
ordinary derivatives normalized individually by \(h^\sigma\).
Indeed in the fixed linear coordinates these are bounded linear
combinations of \eqref{eq:weights}, since
\(h^{\sigma-1/2}=h^\delta\). The global scaled estimates persist
as well. Thus all such normalized derivatives give uniformly bounded
Weyl operators by Section~\ref{sec:plane}. Smooth fixed factors, also
those coming from smooth coordinate changes, preserve the estimates.
The argument may be run in any of the finitely many original charts.

\subsection{Transport past half time}\label{sec:longtransport}

We verify the use of the actual unitaries for these symbols.
The crude bound from 120 derivatives of an amplitude would lose
\(h^{-120\delta}\) here. We use that bound only on high-order
remainders.

In a coordinate change in Lemma~\ref{lem:transport}, expand the test
about the central cotangent transform. Each increment has two chord
factors. An order \(n'\) term has \(2n'\) chord factors and \(n'\)
test derivatives. Taylor expand its remaining smooth coefficients in
the chord as well. A monomial of degree \(m\ge2n'\), upon integration
by parts in momentum, gives \(h^m\) times a Weyl symbol with at most
\(m+n'\) ordinary test derivatives. These derivatives, evaluated at the
central transform, may be expressed by the chain rule using derivatives
in the new chart and fixed smooth coefficients. By the preceding
normalized estimates its norm is
\[
 O(h^{m-\sigma(m+n')}) .
\]
For \(m>0\) the exponent is at least \(m(1-3\sigma/2)>0\).
The term \(m=n'=0\) is exactly the central transform. The same argument
applies to exterior multipliers with a single initial chord factor
and \(n'=0\).

For the Taylor remainder of order \(N\) in the increments, keep
\(2N\) chord factors and \(N\) test derivatives at intermediate
arguments. After the \(2N\) integrations by parts the amplitude,
through 120 scaled derivatives, is
\(O(h^{(2-3\sigma)N-120\delta})\). Indeed at most \(3N\) ordinary
test derivatives have been used and each additional scaled derivative
costs at most \(h^{-\delta}\). Smooth coefficient remainders starting
at chord degree \(m\), with \(n'\) fixed, similarly give
\(O(h^{m-\sigma(m+n')-120\delta})\). Choose first \(N\), then each
remaining truncation order, large enough for a positive power saving
and use the amplitude bound. Smooth chord cutoffs can be removed from
the polynomial terms since away from zero each further momentum
integration gains \(h^{1-\sigma}\). All of this applies on fixed margins.

In the commutator computation with the generator, expand its smooth
localized principal symbol in Fourier exponentials as before. A
phase-space translate of a Weyl symbol has the same operator norm
by unitary position translation and modulation. Multiplication of the
symbol by a phase-space exponential \(e^{i\langle k,Z\rangle}\) also
preserves the norm. The Weyl operator of the half-exponential is
unitary and placing it on both sides gives the claimed product by
the two opposite translations in the Weyl formula. Consequently the
integral third-derivative remainder divided by \(h\) has norm at most
\(C h^{2-3\sigma}\) times the integrable third moment of the Fourier
transform of the generator symbol. Here we used the normalized
derivative bound on the whole localized chart, before translation.
The subprincipal error is \(O(h^{1-\sigma})\) by the first-derivative
bound. The fixed \(O(h^2)\) operator remainder costs \(O(h)\).
Multiplication by fixed smooth symbols agrees with the pointwise
product up to \(O(h^{1-\sigma})\) by the first-order integral formula.

As in Lemma~\ref{lem:transport}, the terms involving \(H_P\beta_i\)
cancel after chart comparison. The terms involving the derivative
of the moving test itself use the original square partition, so they
cancel directly against its time derivative. Integrating these
positive power savings over physical times \(O(T)\) gives \(o(1)\)
in norm. This proves that the representatives of the two selected
operators, after recentering, may be replaced by the Weyl operators
of
\[
 a_\pm(y,z)=\chi(z)g_{h,\pm}(F_{\pm Tv}y).
\]
Only radial factors supported in the given band have been propagated.

\subsection{The smaller transverse scale}\label{sec:fine}

Compute a product on the larger packet blocks of Section~\ref{sec:plane}
in a common chart, inserting the indicated smooth cutoffs on the
symbols. In their common linear canonical coordinates subdivide the
eight \(w\)-coordinates into cubes of side \(J\), keeping both
\((x,\xi)\)-directions at scale \(L\). We justify this second restriction
before freezing any coefficient.

The packet formula after a linear canonical change has a uniformly
rapidly decreasing Gaussian in the transformed integration variable.
Its phase pairs that variable symplectically with the packet separation.
Since the plane and the \(w\)-space are symplectically orthogonal and
the coordinates are canonical, the frequency in the last eight
variables has length equal to the separation there, up to bounded
coordinate factors. Integrate by parts only in these variables.
The unweighted \(w\)-derivatives of both cut symbols are bounded by
Section~\ref{sec:derivatives}. The kernel bound is therefore
\[
 C_N(1+|w-w'|)^{-N}.
\]
In a larger block the available volume is \(O(L^{10})\), so the row
and column integrals for separations greater than \(J\) are at most
\(C_N L^{10}J^{-N}\). Since \(\eta>0\), any power saving follows by
increasing \(N\). Each remaining transverse cube has only a bounded
number of neighbors. Applying the block norm estimate first on these
cubes and then on the larger cubes incurs no factor counting all
the transverse cubes in one larger block.

Fix one such computation, with a common new center and the original
linear coordinates. Increments from the new center satisfy
\(|x|,|\xi|\le C L,\ |w|\le C J\) throughout an enlarged region.
Choose the earlier cutoffs with enough margin to equal one there.
Let \(z_*\) be the new radial coordinate and \(y'_\pm\) the two
translates of a lift of its frame. Our two model symbols are
\begin{equation}\label{eq:models}
 \begin{aligned}
 d_+(x)&=\chi(z_*)g_{h,+}\big(\pi(y'_+N(h^{-\delta}x))\big),\\
 d_-(\xi)&=\chi(z_*)g_{h,-}\big(\pi(y'_-N^-(h^{-\delta}\beta\xi))\big),
 \qquad N^-(u)=I+uE_{ji}.
 \end{aligned}
\end{equation}
The constant \(\beta\) is still computed at the larger block center.

To prove the approximation, use \eqref{eq:factor} at the new center.
At the plus endpoint the main term \(\sqrt h\,x\) in \(q\) is
multiplied by \(h^{-\sigma}\), unchanged by every neutral time.
The difference between the transported \(q\) and \(h^{-\delta}x\)
is \(O(h^{1-\sigma}L^2)\), from the change of differential and the
quadratic Taylor remainder. For each block start the second logarithm
after conjugation is bounded by
\begin{equation}\label{eq:freeze}
 C\big(h^{1/2-\gamma}J+\sqrt h L+h^{1-\sigma}L^2\big)=o(1).
\end{equation}
Here the linear part in each of the other expanding coordinates costs
\(J\) because it vanishes on the distinguished plane at the larger
center. The radial variation is \(O(\sqrt h L)\). The same error bounds
hold after any fixed products of \(L\partial_\xi,J\partial_{w_i}\).
For the linear terms this follows by the sizes of the increments.
For the quadratic remainder one derivative leaves one increment and
one weight, two derivatives leave two weights, and further derivatives
cost at most an additional \(C\sqrt h L\) each. These estimates also
bound derivatives of the change of differential.

In the original test, the function of \((u,V)\) given by
\(f(\pi(y'N(u)\exp V))\) has bounded derivatives for all real \(u\)
and small \(V\), uniformly in \(y'\). In fact \(N(u+z)=N(u)N(z)\)
so differentiation at \(u\) reduces to differentiation at zero with
initial frame \(y'N(u)\) in a compact set. This is why the order in
\eqref{eq:factor} matters. The leading argument \(h^{-\delta}x\) is
constant under the derivatives in \eqref{eq:slice}. The mean value
formula and chain rule now give the \(o(1)\) bound for the difference
from \(d_+\) in all those derivatives. Commutation of \(N\) with the
neutral translations puts the average exactly in the form
\eqref{eq:models}. Average first and then apply the smooth outer
function. For \(d_-\) exchange the distinguished coordinates and use
the opposite entry, with the same bounds.

Multiply the differences by a smooth cutoff at scales \(L,L,J\)
equal to one on a neighborhood of the relevant midpoints with margin
at least \(cJ\). The cutoff preserves \eqref{eq:slice}, and the error
from its complement in each packet block is \(O(L^{10}e^{-c'J^2})\)
by the midpoint formula. Section~\ref{sec:plane} therefore gives
\(o(1)\) block norm differences. The models themselves are bounded
multipliers in position and momentum. Their ordinary scaled
derivatives cost at most \(C_n h^{-\delta n}\), by neutrality and
the same uniform differentiation along the root. They are independent
of \(w\). Hence they enjoy both jump estimates, and we may undo the
intermediate restrictions for their product. Only the outer packet
blocks remain.

\subsection{Fourier restriction and completion of the proof}

After the linear canonical change, the packets of both outer blocks
are phase-space translates of uniformly Schwartz functions centered
within \(O(L)\) of the new center. Indeed the linear implementations
in Proposition~\ref{prop:pair} carry position and frequency shifts
to the transformed shifts, up to phases. Their actions on a centered
Gaussian have uniformly bounded Schwartz seminorms, using a finite
cover by factorizations with bounded invertible position changes.
At the output restrict physical position to \(|x|\le C_1 L\), and
at the input restrict Fourier frequency to \(|\xi|\le C_1 L\).
For sufficiently large \(C_1\) the discarded norm at either end is
\(O_N(L^{-N})\) for every \(N\). For instance, the square of the
Hilbert--Schmidt norm of the discarded packet transform is the
integral of the squared tail norms of the packets over the block,
whose volume is \(O(L^{10})\). These restrictions commute with the
adjacent position and momentum multipliers, respectively. A return
bound on an unrestricted orbit would not follow from
Lemma~\ref{lem:returns}.

In each root parameter, the resulting interval has radius
\(O(h^{-\delta}L)=O(h^{-b-\eta})\), hence at most \(h^{-b-2\eta}\)
for small \(h\). Divide it into at most \(C h^{-b-2\eta+k}\) pieces
of length at most \(h^{-k}\), using \(k<b+2\eta\). For each piece
sum \eqref{eq:length} over the \(h^{-\kappa}\) records and convert
back to position or frequency. The dilation factor in this conversion
is bounded by \(C h^\delta\), since \(|\beta|\) is bounded away from
zero. The nonzero set of each restricted multiplier has length at most
\begin{equation}\label{eq:gain}
 C(1+T)^3h^{\delta-b-2\eta+k-\kappa}
   = C(1+T)^3 h^{k-\delta-2\eta-\kappa}=o(1).
\end{equation}
For measurable position and frequency sets \(I_1,I_2\) the restricted
inverse Fourier transform has kernel
\(\one_{I_1}(x)e^{ix\xi}\one_{I_2}(\xi)/\sqrt{2\pi}\), of squared
integral \(|I_1||I_2|/(2\pi)\). This bounds the squared operator norm.
The multipliers have modulus at most one, and tensoring the resulting
operator with the identity in the other variables preserves the norm.
Thus each model product between outer blocks has norm \(o(1)\)
uniformly. Both row and column estimates and the finite chart reduction
give the same conclusion for the original product.

Passing to \(\HH\) proves the first zero in Theorem~\ref{thm:window}.
Each spectral projection there is fixed by its neighboring continuous
function, so inserting both functions between the projections proves
the second zero. No commutation across the two records is needed.
For \(H=(1+b)/2\), choose
\[
 \frac{3b}{4}<a<\frac{1-b}{4},\qquad
 \frac b2<k<\min(b,2a/3).
\]
These intervals are nonempty for \(0<b<1/4\). At \(\eta=0\) one
has \(3\delta<1/2\), \(H/2+a<1/2\), \(k>\delta\). Taking first
\(\eta>0\) and then \(\kappa>0\) sufficiently small gives
\eqref{eq:window}, and \eqref{eq:code} permits these choices by
decreasing \(\tau,\theta',\theta\). This finishes the proof of
Theorem~\ref{thm:window}.\qed

\section{Simultaneous selection on four anchors}\label{sec:anchors}

Return to the symmetrized system of Section~\ref{sec:grid}. Write
\(\mathbb P(D)=\langle\Omega,D\Omega\rangle\) for the vector state
on projections and, by linearity, on other operators. We now use
the local laws twice. They force many complete tiles, and they allow
us to impose several record conditions on each of these tiles with
a loss linear in \(\ve\).

\subsection{Complete tiles}
For \(A_0\in\cA_4\) and a translation \(t\) put
\[
 V(t,A_0)=\prod_{z\in C_4(A_0)}P(t+z/8).
\]
There are 384 tiles, each with 48 sites and diameter \(7/8\).
At fixed \(t\) these projections are mutually orthogonal. Indeed
any two distinct tiles have points at integer distance eight. Move
the two corresponding low projections to the adjoining ends of the
two products. They kill each other by Proposition~\ref{prop:pair}.
The two basic tile orientations are translates of negatives of each
other. All tile projections therefore have a common expectation \(Q\).

We detail the finite geometry, including how to verify the comparison
of overlapping charts. Enumerate \(\cA_4\) as in Section~\ref{sec:grid}
and use
\[
 Z_e=C_4(0,0,e)\quad(e=0,1),\qquad
 C_4(i,j,k)=(i,j)+Z_{k-i-j}.
\]
Directly \(Z_1=(1,1)-Z_0\). For each of the four ordered pairs of
orientations form \(D_{e,e'}=\{z-z':z\in Z_e,z'\in Z_{e'}\}\).
For each unordered pair of distinct cells add the difference of
their first two indices to its orientation difference set and test
for a vector of norm eight. The counts, obtained by the displayed
tile inequalities, are
\[
\begin{array}{lr}
 \text{distinct tiles of size 48 and integer diameter 7}&384\\
 \text{pairs with a distance-eight witness}&73536\\
 \text{tiles containing zero}&96\\
 \text{distinct traces containing zero}&96 .
\end{array}
\]
The latter traces are the intersections of these 96 tiles with
\(B_4\). For each such tile \(Z\), loop through \(u\in B_4\) with
\(Z-u\subset B_4\). With \(D=B_4\cap(B_4-u)\) test the equality
\begin{equation}\label{eq:chart}
 \{Z'\in\cT_4: Z'\cap D=(Z\cap B_4)-u\}=\{Z-u\}.
\end{equation}
The number of tiles for which no \(u\) passes is zero. This last
enumeration tests all 288 traces at each attempted center. It compares
absences as well as presences on the overlap.

The event of seeing \(Z\cap B_4\) in the first chart implies the
specified mask on the overlap. Its probability there is the same
as in the chart \(u+B_4\). In that chart, outside the exceptional
event of probability at most \(K_1\ve\), \eqref{eq:chart} forces
all sites of \(Z\) to be low. Thus the probability of the first
event is at most \(Q+K_1\ve\). Sum over the disjoint first-chart
events, which account for at least \(p-K_1\ve\). We get
\begin{equation}\label{eq:tile}
 p-K_1\ve\le96(Q+K_1\ve),\qquad
 1-384Q\le(4+388K_1)\ve .
\end{equation}
The second inequality follows by multiplying the first by four
and substituting \(4p=1-4\ve\).

\subsection{The cost of a record test}\label{sec:cost}

Take four consecutive sites spaced by \(1/8\) on a wall line.
Let \(R\) be the product of their low projections. Use a record with
its entire segment strictly between the two middle sites. For this
test put \(S=\one_{[0,\theta]}(D(t))\), with \(t\) its center and
\(f\) as in \eqref{eq:cheap}. In each symmetry summand choose the
function for the corresponding direction, with the same \(\zeta\)
and sufficiently large common \(m_0\). Use identical choices for
every occurrence of the same test.

Within a tile all the site representations and all record averages
so used commute with one another in the following sense. The algebras
of continuous functions at its sites, together with the self-adjoint
averages, generate an abelian algebra. Each individual start is in
the convex hull of the tile. The diameter bound \(7/8\) applies to
the entire hull by convexity. For every pair of fixed smooth tests
at these starts, the commutator norms tend to zero uniformly, before
restriction to the shell. This follows from the subcritical part of
Proposition~\ref{prop:pair} or by selecting moving sites witnessing
a failure of uniformity. The same holds for the normalized sums in
\eqref{eq:average} by the triangle inequality. Spectral projections
then commute by the spectral theorem. This reasoning also applies
to two copies of a tile differing by \((1/64,0)\), since their
combined diameter is at most \(7/8+1/64<1\).

For any moving choice \(z\) of a start on the segment the commuting
positive contractions give
\begin{align*}
 \langle R\Omega,\rho_z(f)R\Omega\rangle
 &\le \mathbb P\big(R(I-P(z))\big)+\mathbb P\big(P(z)\rho_z(f)\big)\\
 &\le K_2\ve+\zeta .
\end{align*}
Indeed on \(I-P(z)\) use \(\rho_z(f)\le I\), and on \(P(z)\) drop
\(R\). The first term uses Proposition~\ref{prop:grids} in the
symmetrized law. The second is bounded by \eqref{eq:cheap} separately
in each summand. This inequality passes to the growing average.
Choose a bounded sequence representing \(R\Omega\) and at each \(h\)
choose a start maximizing its real quadratic form in \eqref{eq:average}
for the direct sum. The resulting sequence of starts qualifies for
the same inequality. Such representatives exist because the quotient
of bounded sequences by the closed subspace of sequences of vanishing
ultranorm is complete. Its quotient norm equals the ultranorm, as
is seen by setting a sequence to zero off a set in the ultrafilter
where its norm is within any given tolerance of the limit.
Since \(D(t)\ge\theta(I-S)\) and \(R\) commutes with \(D(t)\),
\begin{equation}\label{eq:cost}
 \mathbb P\big(R(I-S)\big)\le (K_2\ve+\zeta)/\theta .
\end{equation}

If several mutually orthogonal tiles contain the row and use this
test, the projections \(V(I-S)\) for them are mutually orthogonal
subprojections of \(R(I-S)\). Their sum is thus bounded by \(R(I-S)\).
For a given tile the loss from multiplying by all its applicable
\(S\)'s is bounded by the sum of its individual losses, by commutation
inside that tile. Summing first over tiles for each test charges
\eqref{eq:cost} only once per distinct test. This is a bound on
discarded probabilities, so it does not take a square root of the
error.

\subsection{The displaced family}\label{sec:tests}

Use the following rational parameters in Theorem~\ref{thm:window}.
\begin{equation}\label{eq:params}
 \begin{gathered}
 d=b=1/64,\quad a=1/48,\quad k=11/800,\quad
 \eta=\tau=1/10000,\\
 \theta=1/16,\qquad \theta'=13/200,\qquad H=1+d-5/64 .
 \end{gathered}
\end{equation}
In fact \(H=15/16\), \(H/2+a+\eta<1/2\),
\(3k=33/800<1/24=2a\), \(k<b+2\eta\), and
\(3\delta+2\eta=3/128+2/10000<1/2\).
Taking \(\kappa\) equal to the right side of \eqref{eq:code} gives
\[
 k-\delta-2\eta-\kappa=14987/48000000>0 .
\]
Compare the tiles at \(0\) and \(de\), now writing \(e=(1,0)\).
Use the four source cells
\begin{align*}
 A_1&=(-8,3,-5),& A_2&=(-8,4,-4),\\
 A_3&=(-5,-4,-8),& A_4&=(-4,-5,-8).
\end{align*}
All 384 cells are used on the target side.

A test is a tuple \((s,j,l,m_1,\epsilon)\) with side \(s=0,1\),
root index \(j=0,2\), level \(l\), twice the row midpoint \(m_1\)
and a sign \(\epsilon\). For \(j=0\) the level and position of
\((u,v)\) are \(u,v\), respectively. For \(j=2\) they are \(u+v,u\).
A test applies on its side when the integer tile has, at level \(l\),
the four positions
\[
 (m_1-3)/2,\ (m_1-1)/2,\ (m_1+1)/2,\ (m_1+3)/2.
\]
Before adding \(sde\), take the center of the record at level \(l/8\)
and position \(m_1/16+\epsilon\,5/128\) in site coordinates. The
wall directions increasing position are \((0,1)\) and \((1,-1)\),
respectively. The segment fits strictly between the middle points
since \(5/128+1/48<1/16\). The 32 tests in order, read across rows,
are
\begin{center}
\begin{minipage}{0.96\linewidth}
\footnotesize
\begin{verbatim}
(0,0,-8, -3,-1) (0,0,-8, 11, 1) (0,0,-7, -5,-1) (0,0,-4, -5, 1)
(0,0,-4,  3, 1) (0,0,-4,  5,-1) (0,2,-8,-19,-1) (0,2,-7,-19,-1)
(0,2,-4,-15, 1) (0,2,-4, -5, 1) (0,2,-4, -3,-1) (1,0, 0,-11,-1)
(1,0, 0, 11,-1) (1,0, 1,-13,-1) (1,0, 4,-11, 1) (1,0, 4, -9,-1)
(1,0, 4, -7,-1) (1,0, 4, -5,-1) (1,0, 4, -3, 1) (1,0, 4, -1,-1)
(1,0, 4,  1,-1) (1,0, 4,  3,-1) (1,2, 0,-11,-1) (1,2, 1,-11,-1)
(1,2, 4, -3, 1) (1,2, 4, -1,-1) (1,2, 4,  1,-1) (1,2, 4,  3, 1)
(1,2, 4,  5,-1) (1,2, 4,  7,-1) (1,2, 4,  9,-1) (1,2, 4, 11,-1)
\end{verbatim}
\end{minipage}
\end{center}

For each source \(A_i\) and target \(A_0\), test first whether
\(\normp{z'-z+8de}=8\) for any \(z\in C_4(A_i)\),
\(z'\in C_4(A_0)\), using the difference sets above. Otherwise loop
through applicable source tests, then applicable target tests in the
given order. For equal \(j\), form the target center minus the source
center, say \((u,v)\). Test whether entry \(j\) of \((u,v,u+v)\),
indexed from zero, is \(1+d\), with both remaining entries of absolute
value at most \(H\). Assign the pair to the first successful test.
All comparisons can be made after multiplication of site coordinates
by 384. The counts are
\[
 \begin{array}{c|rrrr}
 i&\text{distance one}&u&u+v&\text{uncovered}\\ \hline
 1&258&110&15&1\\
 2&274&97&12&1\\
 3&258&68&57&1\\
 4&274&61&48&1
 \end{array}
\]
In each row the only uncovered cell is \(A_i\) itself. A further
test on each \(C_4(A_i)\) gives \(z,z'\) there with
\(\normp{z'-z+e}=8\). These loops exhaust the 1536 displaced pairs
and the four endpoint comparisons. Under a hexagon symmetry the
signed root and its neutral direction transform together, so each
successful record comparison satisfies Theorem~\ref{thm:window} in
every summand.

\subsection{A linear deficit and the Haar weight}\label{sec:deficit}

Write \(V_i=V(0,A_i)\), \(V'_A=V(de,A)\). Multiply \(V_i\) by all
its applicable record projections to obtain \(L_i\), and multiply
each \(V'_A\) by its own applicable projections to obtain \(B_A\).
By the preceding enumeration \(L_i B_A=0\) for \(A\ne A_i\).
Indeed the two products have orthogonal factors by the pair rule or
Theorem~\ref{thm:window}, and these can be placed at the adjoining
ends by commutation within each product.

The matching \(V'_{A_i}\) commutes with \(L_i\) by the combined
diameter bound. Consequently \(L_i(I-V'_{A_i})\) is a subprojection
of \(L_i\) orthogonal also to \(B_{A_i}\). All four subprojections
are mutually orthogonal, and they are orthogonal to the mutually
orthogonal family \((B_A)_A\). Hence
\begin{align*}
 \sum_i\mathbb P\big(V_i(I-V'_{A_i})\big)
 &\le \sum_i\mathbb P(V_i-L_i)+1-\sum_A\mathbb P(B_A)\\
 &=1-384Q+\sum_i\mathbb P(V_i-L_i)
                    +\sum_A\mathbb P(V'_A-B_A).
\end{align*}
Use \eqref{eq:tile} and the loss bound \eqref{eq:cost} once for each
of the 32 tests. The unrestricted left side is independent of
\(\zeta\). Sending \(\zeta\) to zero after the operator limits gives
\begin{equation}\label{eq:deficit}
 \sum_i\mathbb P\big(V_i(I-V'_{A_i})\big)
 \le (4+388K_1+32K_2/\theta)\ve .
\end{equation}

For each \(i\) the nine unrestricted translates \(V(jde,A_i)\),
\(0\le j\le8\), involve a union of sites of diameter at most
\(7/8+8d=1\). They commute by Proposition~\ref{prop:pair}.
The first and last are orthogonal by the endpoint test above.
In their binary law, if the first is one there is at least one
transition from one to zero. All eight transition probabilities
equal the summand on the left of \eqref{eq:deficit} by translation.
Summation yields
\begin{equation}\label{eq:contradiction}
 4Q\le8(4+388K_1+32K_2/\theta)\ve .
\end{equation}
If \(\ve\le10^{-14}\), then \eqref{eq:tile} gives
\begin{gather*}
 Q\ge\frac{1/4-(1+97K_1)10^{-14}}{96}>\frac1{400},\\
 8(4+388K_1+32K_2/\theta)10^{-14}
  =\frac{27345800001}{3125000000000}<\frac9{1000}.
\end{gather*}
This contradicts \eqref{eq:contradiction}. Thus \(c=3/4+\ve\)
has the asserted strict lower bound. If \(p=0\) this conclusion
already holds.

For completeness we calculate the wall entropy of Haar measure
directly. Use the trajectory ball volumes in Section~\ref{sec:coding}
with time \(n\). For a sufficiently fine fixed partition, every
length-\(n\) name lies in such a ball, since closeness at integer
times controls the following unit intervals. Its mass is at most
\(C e^{-2n}\). The mean negative logarithm divided by \(n\) gives
entropy at least two. Conversely, for any measurable partition with
\(d_0\) letters take compact cores in its atoms of total mass
\(1-\epsilon\) or greater, \(0<\epsilon<1/2\). Use a trajectory
cover of diameter less than the minimum distance between distinct
nonempty cores, disjointized into at most \(C_\epsilon e^{2n}\) pieces
by the same packing proof. In a given piece the letter at each time
is determined whenever the point at that time belongs to a core.
The entropy of that letter conditional on the piece partition is at
most
\[
 -\epsilon\log\epsilon-(1-\epsilon)\log(1-\epsilon)
       +\epsilon\log d_0 .
\]
Indeed first encode the exceptional indicator, of probability at most
\(\epsilon\) by invariance, then the letter on the exceptional event.
The chain rule bounds the name entropy by the logarithm of the cover
size plus \(n\) times this quantity. Divide by \(n\), let \(n\) tend
to infinity and then \(\epsilon\) decrease to zero. This gives
\(h_m(F_W)=2\). Affinity now yields \(h_\mu(F_W)=2c\). Each compact
\(A\)-orbit is a two-dimensional torus, of Haar measure zero in the
eight-dimensional \(Y\). Countable subadditivity for \(m\) proves
the final assertion of Theorem~\ref{thm:haar}.\qed

\section{Mass at different powers of the radius}\label{sec:packets}

Use the original representation without the symmetry average.
Let \(F\subset Y\) be a finite union of compact \(A\)-orbits. We
may suppose \(F\ne\varnothing\). Each lifted orbit covers an orbit
downstairs by a finite covering. Indeed the stabilizer in \(A\)
upstairs is the kernel of the sign homomorphism from the stabilizer
downstairs to \(M\), so has finite index in that lattice. There
are finitely many such lifted tori. Distinct tori are disjoint
compact sets and on the same torus a translation-invariant metric
separates distinct points by a constant distance under translation.
Thus two points of \(\pi^{-1}F\) which approach one another under a
backward wall translation agree. The stabilizer argument of
Lemma~\ref{lem:leaf} proves \eqref{eq:leaf} for \(F\) itself.
Proposition~\ref{prop:pair} applies with no assumption on \(p\).

\subsection{The packet observation and nested projections}

Use the charts and exterior functions \(\beta_i\) of \eqref{eq:weyl}.
In chart \(i\) extend the coordinate half-density \(u_i=\beta_i\psi_h\)
by zero to \(\R^5\). For \(Z=(q',p')\) in that chart let
\[
 \phi^h_Z(x)=(\pi h)^{-5/4}
 e^{-|x-q'|^2/(2h)} e^{i p'\cdot(x-q'/2)/h}.
\]
Fix an open radial band \(\mathcal B\) containing the limiting shell
with closure inside the smaller generator band. Define
\begin{equation}\label{eq:packetmass}
 M_h(r)=\sum_i\int_{\substack{(y,z)\in\mathcal B\text{ in chart }i\\
                         \dist(y,F)\le r}}
   |\langle\phi^h_Z,u_i\rangle|^2\,\frac{dZ}{(2\pi h)^5},
\end{equation}
where \(Z\) is the canonical coordinate of \((y,z)\). Use chart
interiors containing the position supports with fixed margins. The
omitted position tails are negligible by Gaussian decay. The full
packet transforms have total squared norm \(\sum_i\|u_i\|^2=1\).
By Lemma~\ref{lem:transport} and the fixed shell limit the mass outside
any fixed neighborhood of the shell is \(o(1)\), using a fixed cutoff
supported there and equal to one closer to the shell. Hence changing
the band or inserting a fixed radial cutoff equal to one near the shell
costs \(o(1)\), uniformly in \(r\). For fixed continuity radii \(R\)
of the distance distribution,
\[
 M_h(R)\longrightarrow\mu\{y:\dist(y,F)\le R\}.
\]

For \(0<r<1/2\) use a smooth function \(a_{r,h}\) equal to one
within \(h^r\) of \(F\), zero outside \(2h^r\), valued in \([0,1]\).
It can be made by applying a fixed smooth cutoff to squared distance
divided by \(h^{2r}\) in disjoint tubular neighborhoods. In normal
coordinates its derivatives of order \(j\) are \(O_j(h^{-rj})\).
For small \(h\) write \(A_r(x)\) for the operator on \(\HH\) represented
by \(U_h(x)\Op_h(\chi a_{r,h})U_h(x)^*\). As for \(D(t)\), subcritical
products ensure preservation of \(\HH\), independence of the fixed
radial cutoff and positivity with norm at most one. Packet integrals
of these tests agree with the corresponding Weyl expectations at
zero up to \(o(1)\). At one site all the \(A_r\) commute, and if
\(r<r'\), the plateau property gives \(A_r A_{r'}=A_{r'}\) there.

Set \(Q_0(x)=\rho_x(\one_F)\). For \(0<s<1/2\) let \(Q_s(x)\)
be the orthogonal projection with range
\[
 \ran Q_s(x)=\overline{\operatorname{span}}
     \{\ran A_r(x):r\in\Q,\ s<r<1/2\}.
\]
These projections are covariant. Set
\(q_s=\ex{Q_s(0)}\), \(q_0=q=\mu(F)\). The strict inequalities on
the exponents allow independent fixed factors in the radii. In
particular, for \(0<t<s<1/2\) and \(C>0\),
\begin{equation}\label{eq:sandwich}
 q_s\le\lim_{\mathcal U} M_h(C h^s)\le q_t .
\end{equation}
For the first inequality take any finite collection of defining
exponents and choose a rational \(r\) strictly between \(s\) and
their minimum. Then \(A_r(0)\) is the identity on the span of their
ranges, and its support fits in the stated tube. Since a positive
contraction acting identically on a closed space dominates the
projection onto it, the lower bound follows by increasing the finite
span. For the other inequality take \(r\in(t,s)\) rational. Its
plateau contains the tube and \(A_r(0)\le Q_t(0)\). Positivity of
the packet observation justifies these support comparisons.

\begin{lemma}[Propagation of inclusions]\label{lem:nested}
For \(0\le t<s<1/2\) and \(\normp{x-y}\le s-t\),
\begin{equation}\label{eq:include}
 Q_s(x)\le Q_t(y).
\end{equation}
This holds for moving sites. For \(0\le t<1/2\), the \(Q_t\)'s commute
at distances at most \(1-2t\) and are orthogonal throughout the interval
of distances \([1-2t,1+2t]\).
\end{lemma}
\begin{proof}
Translate \(x\) to zero and put \(d=\normp{y-x}\). On the support of
a defining test at power \(r>s\), the translated point lies within
\(C h^{r-d}\) of \(F\). Indeed express the initial displacement from
a nearest point of \(F\) in a small frame chart and conjugate by
the diagonal translation. Its logarithm has norm at most \(C h^{-d}h^r\),
and \(F\) is invariant. For \(t>0\) choose a rational \(r'>t\) with
\(r'+s-t<\min(r,1/2)\). The plateau of the test at \(y\) with exponent
\(r'\) then covers the translated support. Its transport budget is
at most \(r'+s-t<1/2\). Subcritical transport and composition give
\(A_{r'}(y)A_r(x)=A_r(x)\), proving the inclusion. If \(t=0\), a
smooth \(f\) vanishing on \(F\) instead has supremum \(O(h^{r-d})\)
there after transport. Thus \(\rho_y(f) A_r(x)=0\). By uniform
approximation the same holds for all continuous functions vanishing
on \(F\), since one may cut off near \(F\) before smoothing. The
spectral theorem gives \eqref{eq:include}. The estimate with \(f\)
holds uniformly over any collection of such \(y\)'s with a common
power margin. It also applies to their normalized averages before
passage to the limit, by the norm bound for products with the fixed
defining test and the common radial localization.

For \(t>0\) and distance bounded strictly below \(1-2t\), translate
the pair to opposite half-displacements. Use defining powers
decreasing to \(t\), which suffice by nesting of the ranges.
Both derivative exponents including the half-displacement are
strictly below \(1/2\) for a tail of these powers. Hence the operators
commute by Lemma~\ref{lem:transport}, as do their range projections
and the projections onto the closed increasing spans.
For \(1-2t\le d\le1+2t\), change the separation along its line to
exactly one, moving each endpoint by \(|1-d|/2\le t\).
By \eqref{eq:include} both projections are dominated by \(Q_0\)'s
at distance one, which are orthogonal. This also handles moving
distances approaching \(1-2t\) from below if commutation is required
there. For any defining exponents \(r_1,r_2>t\) choose
\(t<t'<\min(r_1,r_2)\). On a set in the ultrafilter the distance
then lies in \([1-2t',1+2t']\), and the defining ranges lie in the
two orthogonal \(Q_{t'}\)'s. Take their closed spans. The case \(t=0\)
is Proposition~\ref{prop:pair}.
\end{proof}

\subsection{Connected components on a grid}\label{sec:components}

The next counting step needs a substitute for a global random subset
of the plane. We give it for a stationary family of projections \(P_x\)
on \(\Z^2\), with translation-invariant vector expectations of all
translated words. Suppose they commute when the grid distance is at
most a positive integer \(N\) and are orthogonal at distance \(N\).
Use edges with steps in \(\cV\) and write \(P_C=\prod_{x\in C}P_x\)
on nonempty finite sets of diameter less than \(N\).

\begin{lemma}[Component decomposition]\label{lem:component}
For each finite connected \(S\) of diameter less than \(N\) there
is a projection \(J_S\) requiring all its sites and excluding all
its exterior neighbors. For every such connected \(C\),
\begin{equation}\label{eq:component}
 P_C=\sum_{S\supseteq C} J_S ,
\end{equation}
an orthogonal sum over connected sets of diameter less than \(N\).
\end{lemma}
\begin{proof}
A connected set with diameter at least \(N\) contains a pair at
distance \(N\), by traversing a path from one endpoint of a diameter
pair until that distance is first reached. Thus a connected set
of simultaneously required sites cannot grow past this distance.

Every exterior neighbor \(y\) of \(S\) is at distance at most \(N\)
from every site of \(S\), since \(y\) touches one of them. If equality
occurs for any site, \(P_yP_S=0\). Omit such neighbors from a list
\(D_S\) of exterior neighbors. Any two remaining ones are at distance
at most \(N\), by going from the first to a site in \(S\) touching the
second. Thus
\[
 J_S=P_S\prod_{y\in D_S}(I-P_y)
\]
is a commuting product. It is dominated also by each omitted complement.
Distinct connected sets containing \(C\) have a site of one which is an
exterior neighbor of the other, by a first exit along a path from
\(C\). Their \(J_S\)'s are therefore orthogonal.

All candidates lie in a finite ball of radius \(N-1\) about any point
of \(C\). Induct downwards in the size of \(C\) among candidates
containing this point. For every \(y\in D_C\) the set \(C\cup\{y\}\)
is an allowed enlargement. By induction \(\ran(P_C P_y)\) is spanned
by the ranges of its component projections. A vector in \(\ran P_C\)
orthogonal to all \(J_S\)'s for strict enlargements thus has \(P_y v=0\)
for each such \(y\), using commutation with \(P_C\). It already has
this property for the omitted neighbors, so it lies in \(\ran J_C\).
Conversely every summand is dominated by \(P_C\). For a maximal set
there are no allowed enlargements and \(J_C=P_C\), starting the
induction.
\end{proof}

For each translation class use a representative \(S\) and set
\(w(S)=\ex{J_S}\). The number of classes is finite by the radius
bound. Define \(K_l(S)=\{z\in\Z^2:z+B_l\subseteq S\}\) for \(2l<N\).
The ball \(B_l\) is connected, since a nonzero point may be moved
one step towards zero in a sector between consecutive vertices.
Counting the translates containing the origin or \(B_l\) in
\eqref{eq:component} gives
\begin{equation}\label{eq:weightsum}
 \ex{P_{\{0\}}}=\sum_S |S|w(S),\qquad
 \ex{P_{B_l}}=\sum_S |K_l(S)|w(S).
\end{equation}
Indeed a finite nonempty set has no nontrivial translation stabilizer,
and the translating vectors are the negatives of the sites counted.
Every projection sum used here is over components sharing a common
site.

\subsection{Planar erosion and the relative inequality}\label{sec:erosion}

Take \(l\ge2\), \(2l<N\), and \(K=K_l(S)\ne\varnothing\). In each
of the three coordinates \(u,v,u+v\) the range of \(K\) has length
at most \(N-1-2l\). To see this add the two extreme displacements
of the corresponding coordinate in \(B_l\) to points realizing its
extrema on \(K\). Their translates lie in \(S\).
Thicken \(K,S\) by the square \([-1/2,1/2]^2\) to obtain
\(\widetilde K,\widetilde S\) with areas \(|K|,|S|\).
The difference set \(\widetilde K-\widetilde K\) lies in the real
hexagon of radius \(N+1-2l\), since the square has diameter two.
A real ball of radius \(r\) has area \(3r^2\), by removing two
triangles of area \(r^2/2\) from a square of side \(2r\).
The planar Brunn--Minkowski inequality \cite{Gardner} applied to
\(\widetilde K\) and \(-\widetilde K\) gives
\[
 2\sqrt{|K|}\le\sqrt3\,(N+1-2l).
\]
Also \(\widetilde K\) plus the real ball of radius \(l-2\) is contained
in \(\widetilde S\). Indeed round the sum of the half-square displacement
and the ball displacement coordinatewise to the nearest integer.
The initial half-square vector and the rounding error each have
norm at most one. The rounded vector is in \(B_l\) and the remaining
error is in the half-square. A second application gives
\[
 \sqrt{|S|}\ge\sqrt{|K|}+\sqrt3\,(l-2).
\]
Since \(x/(x+\sqrt3(l-2))\) is nondecreasing for \(x>0\),
\begin{equation}\label{eq:erosion}
 \frac{|K_l(S)|}{|S|}\le
 \left(\frac{N+1-2l}{N-3}\right)^2 .
\end{equation}
The estimate is automatic for empty \(K_l(S)\).

For \(0\le t<s<1/2\), sample \(Q_t\) on the grid of mesh
\((1-2t)/N\). Lemma~\ref{lem:nested} gives precisely the commutation
and exclusion hypotheses. Put \(l=\lfloor N(s-t)/(1-2t)\rfloor\).
Then \(2l<N\), and \(l\ge2\) for sufficiently large \(N\).
By \eqref{eq:include}, \(Q_s(0)\le P_{B_l}\). Equations
\eqref{eq:weightsum} and \eqref{eq:erosion} give the bound with
the latter ratio times \(q_t\). Letting \(N\to\infty\) proves
\begin{equation}\label{eq:profile}
 q_s\le\left(\frac{1-2s}{1-2t}\right)^2q_t .
\end{equation}

Choose a subsequence realizing \(m_s(C)\) and use an ultrafilter
on it. For each \(t<r<s\) the upper bound in \eqref{eq:sandwich}
gives \(m_s(C)\le q_r\). Apply \eqref{eq:profile} to \(r,t\).
For \(t>0\), the lower bound in \eqref{eq:sandwich} at exponent
\(t\) gives \(q_t\le\lim_{\mathcal U}M_h(C'h^t)\le m_t(C')\).
For \(t=0\) use \(q_0=q\). Let \(r\uparrow s\) to obtain
\eqref{eq:relative}. This does not require continuity of \(s\mapsto q_s\).

Two consequences describe what is lost at moving scales. For any
positive radius \(\sqrt h\exp(o(T))\) the packet mass tends to zero,
since the radius is eventually smaller than \(h^s\) for each fixed
\(s<1/2\), and then \(s\) can increase to \(1/2\). Also
\[
 \lim_{R\downarrow0}\liminf_{h\to0}
     \big(M_h(R)-M_h(C h^s)\big)\ \ge\ 4s(1-s)q
\]
along continuity radii \(R\). Indeed take the fixed-radius limit
and subtract the upper limit of the inner mass, then use
\(1-(1-2s)^2=4s(1-s)\). The two orders of limits play different roles.

\section{Clipping the corners near the packet scale}\label{sec:clipped}

The factor \(q\) in \eqref{eq:relative} can be reduced when \(s\)
is close to \(1/2\) and \(q\) is large. We construct a planar region
in which every pair at distance at least \(1-2s\) has orthogonal
projections. The cuts at the corners ensure enough room for two
neutral segments when the distance exceeds \(1+2s\).

Let \(249/500\le s<1/2\) and put
\[
 \Delta=1-2s,\qquad b=11/200,\qquad a=42/1000,\qquad
 f_0=17/100,\qquad R=(1+2s+b)/2 .
\]
Use the open set
\[
 \mathcal D=\{(u,v):\normp{(u,v)}<R,\
        \max(|u-v|,|2u+v|,|u+2v|)<2R-f_0\}.
\]
At \((R,0)\) the removed triangle has coordinates
\(R-u,R-u-v\ge0\) with sum at most \(f_0\), of absolute Jacobian
one. The other vertices are equivalent by the hexagon symmetries,
which permute the three extra forms up to signs. The triangles are
disjoint since \(2f_0<R\). Thus
\begin{equation}\label{eq:area}
 |\mathcal D|=3(R^2-f_0^2).
\end{equation}

\begin{lemma}\label{lem:clip}
If \(x_1,x_2\in\mathcal D\) and \(\normp{x_2-x_1}\ge\Delta\),
then \(Q_s(x_1)Q_s(x_2)=0\).
\end{lemma}
\begin{proof}
For distance at most \(1+2s\) use Lemma~\ref{lem:nested}.
Otherwise label the signed roots so that
\[
 x_2-x_1=(d,-y),\qquad 0\le y\le d,\qquad
 1+2s<d<2R .
\]
This merely chooses the maximal signed root as \(u\) and labels
the other two accordingly. The symmetry is used for coordinates,
without changing the state. The clipping inequalities on the
difference give
\[
 2d-y<4R-2f_0,\qquad d+y<4R-2f_0.
\]
Hence both \(y\) and \(d-y\) exceed \(2d-4R+2f_0>2f_0-2b\).

Put \(r=(d-1-b)/2\), so \(s-b/2<r<s\) and \(r>2a\).
Move \(x_1\) by \((r,-z_1)\) and \(x_2\) by \((-r,z_2)\), with
\(a\le z_i\le r-a\). Each new vertical segment of radius \(a\)
is within distance \(r\) of its original point, since its varying
vertical displacement lies between \(-r\) and zero or between zero
and \(r\), with the opposite sign to its horizontal displacement.
The difference of the new centers is
\((1+b,-(y-z_1-z_2))\). The attainable values of \(y-z_1-z_2\)
form the entire interval \([y-2r+2a,y-2a]\). Its upper endpoint
exceeds \(2f_0-2b-2a=146/1000\). Its lower endpoint equals
\(1+b-(d-y)+2a<1+b-146/1000\).
Since \(2(145/1000)<1+b\), we may take
\[
 145/1000\le y-z_1-z_2\le1+b-145/1000.
\]
Use the two vertical records with
\[
 H=1+b-145/1000,\qquad k=279/10000,\qquad
 \eta=\kappa=1/10000 .
\]
Here \(H/2+a+\eta=4971/10000<1/2\),
\(3k=837/10000<2a\), \(0<k<b+2\eta\),
\(3\delta+2\eta=827/10000<1/2\) and
\(k-\delta-2\eta-\kappa=1/10000>0\).
For example \(\tau=\theta'=1/100000\) and \(\theta=\theta'/2\)
satisfy \eqref{eq:code}. Use tests zero on \(F\).
At every start of each record the average summand annihilates
the defining ranges of \(Q_s(x_i)\) in the limit, uniformly by
the strict margin \(r<s\) in Lemma~\ref{lem:nested}. Thus each
\(Q_s(x_i)\) is dominated by the kernel projection of the respective
average and hence by its selected projection. Theorem~\ref{thm:window}
gives the claim.
\end{proof}

The lattice
\[
 \Lambda=\Z(1,1)+\Z(2,-1)
        =\{(i,j)\in\Z^2:i\equiv j\pmod 3\}
\]
has covolume three by its determinant. The congruence follows
from the generators and defines a sublattice of index three, proving
equality. Its minimum norm is two, since none of the six unit
vectors satisfies the congruence and \((1,1)\) has norm two.
A translate of \((\Delta/2)\Lambda\) has spacing at least \(\Delta\)
and covolume \(3\Delta^2/4\). If it has \(n'\) points in \(\mathcal D\),
their projections are mutually orthogonal by Lemma~\ref{lem:clip}
and give \(n'q_s\le1\). Integrate the counting function over a
fundamental parallelogram. The integrals of the individual translated
indicators sum to \(|\mathcal D|\) since the translated parallelograms
tile the plane up to null boundaries. Dividing by the covolume and
using \eqref{eq:area} gives
\begin{equation}\label{eq:clipped}
 q_s\le\frac{\Delta^2}{4(R^2-f_0^2)} .
\end{equation}
At \(s=249/500\) the coefficient is
\(1000000/4091001<245/1000\), and it decreases with \(s\).
The strict geometric inequalities depending on \(s\) hold also in
a left neighborhood of \(249/500\). Thus we can use
\eqref{eq:sandwich} with exponents increasing to any stated \(s\)
from below, including the lower endpoint, and take the limit of
the continuous right side in \eqref{eq:clipped}. Combining with
\eqref{eq:relative} proves Theorem~\ref{thm:tubes}.\qed

\section{Unread measurements and interference}\label{sec:measurement}

At a site \(y\) let \((B_i)\) be the spectral projections of a finite
Borel partition of \(Y\) of mesh at most \(r\) for \(\rho_y\).
The map on observables
\[
 \Phi_y(D)=\sum_i B_i D B_i
\]
describes a measurement whose outcome is discarded. It is positive
and unital because the \(B_i\)'s are orthogonal and sum to \(I\).
We work throughout on \(\HH\). No regularity of partition boundaries
with respect to a sequence of approximating measures is required.

\begin{proposition}\label{prop:pinch}
Let \(0\le s<1/2\) and \(x,y\) be fixed sites. If
\(1-s\le\normp{x-y}\le1+s\), then
\begin{equation}\label{eq:pinch}
 0\le\Phi_y(Q_s(x))\le C r^j I,
\end{equation}
where \(j=2\) in a wall direction and \(j=1\) otherwise.
At distances strictly below \(1-s\) the map fixes \(Q_s(x)\).
For \(s=0\) one may also use \(P(x)\) for the carrier \(E\).
\end{proposition}
\begin{proof}
First take \(s=0\), distance one and denote either projection by \(P\).
By Proposition~\ref{prop:pair}, for every unit vector in \(\ran P\)
the spectral distribution at \(y\) lifts to a probability on \(Y'\)
invariant under the \(j\)-dimensional opposite root subgroup.

Such a probability gives the lift of any ball of radius \(r\) mass
at most \(C r^j\). In fact use the commuting root coordinates \(w\)
on a fixed small parameter cube \(D\). The local orbit maps
\(w\mapsto y'\exp(\sum w_i E_i)\) are injective there with uniform
inverse Lipschitz bounds. This follows in a uniform right exponential
chart on the compact frame space, since the root coordinates are
independent. For small \(r\) the lift of a ball lies in a bounded
number of balls of radius \(C' r\) by the finite smooth cover.
Each has preimage in \(D\) of diameter at most \(C''r\), and hence
volume \(O(r^j)\). Average the indicator over \(D\), integrate in
\(y'\) and use invariance. The bound for larger \(r\) follows by
increasing \(C\).

Each nonempty partition cell lies in such a ball. Thus
\(\|P B_i P\|\le C r^j\) by testing its positive quadratic form on
\(\ran P\). Since \(P B_i P\) and \(B_i P B_i\) are the two squares
\(A^*A,AA^*\) of \(A=B_iP\), they have the same norm.
Consequently \(B_i P B_i\le C r^j B_i\), and summing proves
\eqref{eq:pinch} at distance one. At smaller fixed distances all
spectral projections commute by Proposition~\ref{prop:pair}.

For \(s>0\) in the indicated interval take \(z\) on the ray from
\(y\) through \(x\) at distance one from \(y\). Then
\(\normp{x-z}\le s\), so \eqref{eq:include} and positivity bound
\(\Phi_y(Q_s(x))\) by \(\Phi_y(Q_0(z))\). For \(d=\normp{x-y}<1-s\)
choose defining exponents \(r'>s\) decreasing to \(s\) with
\(d+r'<1\). One can recenter so that the \(x\)-test travels a
distance \(a_1\ge0\) and the \(y\)-test a distance \(d-a_1\ge0\),
with \(a_1+r'<1/2\) and \(d-a_1<1/2\). For example use \(a_1=0\)
when \(d<1/2\), and otherwise choose
\(d-1/2<a_1<\min(d,1/2-r')\). The two subcritical tests commute.
Taking spectral projections and increasing spans gives commutation
with \(Q_s(x)\), hence the equality.
\end{proof}

The upper bound persists on applying any further positive unital
maps to the observable in \eqref{eq:pinch}. There is also a
multi-step bound allowing different walls. At step \(i\) choose
\(L_i\le Q_{s_i}(x_i)\) an orthogonal projection, for example a
further selection by commuting record projections. Use the allowed
replacement by the carrier at \(s_i=0\) if desired. Let \(B_{i,l}\)
belong to a partition of mesh \(r_i\) at a site in the corresponding
distance interval, and let \(j_i\) be its root dimension. Then
\begin{equation}\label{eq:many}
 \sum_{l_1,\ldots,l_k}
 \|L_k B_{k,l_k}\cdots L_1 B_{1,l_1}v\|^2
 \le \|v\|^2\prod_{i=1}^k C r_i^{j_i}.
\end{equation}
Indeed the last outcome sum with the preceding vector \(w\) fixed
equals \(\langle w,\Phi_{y_k}(L_k)w\rangle\), bounded by
\(C r_k^{j_k}\|w\|^2\) by order preservation. Iterate in reverse.
No pair of stages has been commuted.

By contrast, summing the vectors first yields \(L_k\cdots L_1 v\),
since each partition sums to \(I\). In particular for a unit wall
and \(P=Q_0(x)\) at critical separation,
\begin{equation}\label{eq:interference}
 \sum_{i\ne l}\langle B_i\Omega,P B_l\Omega\rangle
 =q-\ex{\Phi_y(P)}=q+O(r^2).
\end{equation}
This follows by inserting \(\sum_i B_i=I\) on both sides of \(P\)
and removing the diagonal terms, whose sum lies in \([0,C r^2]\).
The same identity holds with \(q_s,Q_s(x)\) in the allowed wall
interval, and with \(p,P(x)\) at the critical wall. This proves
Theorem~\ref{thm:measurement}. Vanishing of the net off-diagonal
term along even one refining sequence at a critical vertex would
force the corresponding mass to vanish. Invariance of \(\Omega\)
under the unmeasured evolution alone gives no such comparison
with the measured state.

\section{A boundary of the record and measurement argument}\label{sec:boundary}

There are two separate limitations. In the balanced comparison,
\eqref{eq:gain} requires \(k>b/2\) even before allowing for the
number of records and the enlargement of the blocks. The determinant
estimate needs \(3k<2a\). The other two roots require
\(a<(1-b)/4\). Thus the interval \(3b/4<a<(1-b)/4\) closes at
\(b=1/4\). This gives no lower bound on the true operator product
at or beyond that endpoint.

A second limitation persists when all the proved pair comparisons
are used simultaneously. We describe it by a stationary operator
model. The assertions concern the consequences of the analysis at
fixed macroscopic sites and the specified averages. They do not assert
that a quantum limit realizes the model.

\begin{proposition}[An abstract law of mass \(16/81\)]\label{prop:model}
There exist covariant representations of \(C(Y)\), an invariant unit
vector and nested projections \(Q_s^*(x)\), \(0\le s<1/2\), with
the following properties.
\begin{enumerate}
\item The one-site distribution is \(c^*m+p^*\nu\), where \(\nu\)
is invariant probability on a periodic flat \(F\) and
\[
 p^*=\frac{16}{81},\qquad c^*=\frac{65}{81}.
\]
The projection \(P_x^*=Q_0^*(x)\) is the spectral projection of \(F\).
The site algebras commute at distances strictly below one, although
some distant \(P_x^*,P_y^*\) do not commute.
\item The local exclusions, inclusions of Lemma~\ref{lem:nested},
critical compressions and bounds of Proposition~\ref{prop:pinch}
hold. The expectations satisfy
\[
 q_s^*=\ex{Q_s^*(x)}=\frac{16}{81}(1-2s)^2.
\]
In particular \eqref{eq:profile} holds with equality for every
pair of powers, and \eqref{eq:clipped} holds in its stated range.
\item For averages of fixed tests sampled along neutral segments
as specified below, all the selected pair zeros of
Theorem~\ref{thm:window} hold. Two incompatible selections give
zero even with arbitrary intervening factors in the algebra of
the indicated site, tube and record observations.
\end{enumerate}
\end{proposition}

We give the construction and proof, beginning with a smaller example
that illustrates the role of the distinguished level.

\subsection{Two periodic sets of low sites}\label{sec:laws}

For a lattice \(\mathcal L\) in the time plane, take \(z\) uniformly
distributed modulo \(\mathcal L\). Declare a site low when it belongs
to an open ball of radius \(r_0\) about some \(c\in z+\mathcal L\).
In the examples the balls are disjoint, so the center \(c_x(z)\)
on the low event at \(x\) is unique as a point of the plane. Write
\(l_x(z)\) for this event's indicator. Uniform translation gives
probability \(3r_0^2/\operatorname{covol}(\mathcal L)\).

First let \(\mathcal L=4\Z^2\), \(r_0=1/32\). The low probability
is \(3/16384\). For every signed root \(\alpha\), the difference
of the \(\alpha\)-levels of two low sites is within \(1/16\) of
\(4\Z\), regardless of their other coordinates. A segment neutral
for \(\alpha\) has constant level. Thus two such segments with
absolute level difference in \([1,2]\), or anywhere in
\((1/16,4-1/16)\), cannot each meet the low set. This applies in
words of every length containing such a pair, independently of
sampling density. Four consecutive low sites of mesh \(1/8\) are
impossible in this example, though arbitrarily long finite rows
occur with sufficiently fine mesh. More generally a positive
forbidden interval \([a_0,b_0]\), \(a_0>0\), can be avoided with
positive marginal by using radius \(r_0<a_0/2\) and a square
period larger than \(b_0+2r_0\).

For the larger example put
\begin{equation}\label{eq:lattice}
 \mathcal L=\lambda_0\Lambda,\qquad \lambda_0=9/8,\qquad r_0=1/2 .
\end{equation}
Centers are at least \(2\lambda_0\) apart and the covolume is
\(3\lambda_0^2\). Two low points in the same ball have distance
strictly below one. In different balls they have distance strictly
greater than \(2\lambda_0-1=5/4\). The marginal is
\(1/(4\lambda_0^2)=16/81\). This time four consecutive low sites
of mesh \(1/8\) have positive probability, since their midpoint may
lie in a small open neighborhood of a center.

For any comparison in \eqref{eq:window}, take one arbitrary point
from each of its neutral segments. Their distinguished level
difference remains \(1+b\). Each other absolute gap is bounded by
\(H+2a<1\) because the two neutral displacements cost at most \(a\)
each in every root. Thus the distance is exactly \(1+b\in(1,5/4)\).
The two segments cannot both meet the low set. Replacing
\(\lambda_0\) by \(3/2\) would avoid all binary distances in \([1,2]\)
with marginal \(1/9\). The same operator construction below works
in each case.

\subsection{Site representations}\label{sec:modelspace}

Take a compact \(A\)-orbit \(F\) and its translation-invariant
probability \(\nu\). Such an orbit exists here. For example let
\(a_*=\operatorname{diag}(e,1,e^{-1})\) and take a recurrent point
\(\Gamma g\) of right translation by \(a_*\) for Haar probability.
Recurrence follows by applying measure recurrence to a countable
base. For \(n\to\infty\) along return times there are
\(\gamma_n\in\Gamma\) with
\(\gamma_n g a_*^n=g u_n\), \(u_n\to I\).
The matrix \(g^{-1}\gamma_n^{-1}g=a_*^n u_n^{-1}\) has three
distinct positive real eigenvalues for large \(n\). Its row disks
are centered at \(e^n(1+o(1)),1+o(1),e^{-n}(1+o(1))\), with radii
\(o(1)\) times the respective scales. Each disjoint disk contains
one eigenvalue, by scaling the off-diagonal entries continuously
from zero and using the row bound from a maximal eigenvector entry.
Complex conjugation forces each eigenvalue to be real.
Fix such a \(\gamma_n^{-1}=\gamma\) with centralizer \(C_\gamma\)
conjugate to \(MA\). The quotient
\((\Gamma\cap C_\gamma)\backslash C_\gamma\) is compact. Indeed
given \(c_i\in C_\gamma\), pass to a subsequence and take
\(\eta_i\in\Gamma\) such that \(\eta_i c_i\) converges by compactness
of \(Y'\). Then \(\eta_i\gamma\eta_i^{-1}\) converges and is eventually
constant by discreteness. For a fixed index \(i_0\) on this tail,
\(\eta_{i_0}^{-1}\eta_i\in\Gamma\cap C_\gamma\) and their products
with \(c_i\) converge. The identity component of \(C_\gamma\) has
finite index and its image in this quotient is closed, since the
other components have open images. Conjugating the orbit coordinates
and projecting to \(Y\) gives the required compact \(A\)-orbit.

Use the Hilbert space
\begin{equation}\label{eq:modelspace}
 L^2(\fraka/\mathcal L,dz)\ \otimes\ \C^3\ \otimes\
 L^2(F,\nu)\ \otimes\ \bigotimes_{x\in\fraka}^{\,1} L^2(Y,m),
\end{equation}
where \(dz\) is probability measure. The last factor is the completion
of the span of tensors equal to the reference vector \(1\) outside
finitely many sites. Pairings of such tensors are finite products.
For any set \(I\) of sites let \(W(I)\) project the factors there
onto their reference vectors. On a finite tensor only finitely many
nonidentity actions are involved. These orthogonal projections extend
by continuity and satisfy \(W(I)W(I')=W(I\cup I')\).

In an orthonormal basis \(e_0,e_1,e_2\) of \(\C^3\) let \(R_c\)
project onto the span of \(e_0\) and
\[
 \cos(\pi c_1/16)e_1+\sin(\pi c_1/16)e_2 ,
\]
where \(c_1\) is the first planar coordinate of the actual center.
Set
\[
 \mathcal N_s(x)=\{y:1-s\le\normp{x-y}\le1+s\},\qquad
 P_x^*=l_x R_{c_x(z)}W(\mathcal N_0(x)).
\]
The expression is zero off the low event. These are measurable
operator multipliers in \(z\), since on a fundamental domain the
possible centers at a fixed site are measurable translates of \(z\)
from finitely many lattice cells. Let \(L(g)\) multiply by \(g|_F\)
on \(L^2(F,\nu)\), and \(H_x(g)\) by \(g\) on the \(Y\)-factor at
\(x\). Define
\begin{equation}\label{eq:modelrho}
 \rho_x^*(g)=P_x^*L(g)+(I-P_x^*)H_x(g).
\end{equation}
Both multipliers commute with \(P_x^*\) since \(x\notin\mathcal N_0(x)\).
The formula is a unital star representation, and its spectral
projection of \(F\) is exactly \(P_x^*\) since \(m(F)=0\).

Use the unit vector \(\Omega\) constant on the probability spaces,
with middle vector \(e_0\). Translation by \(t\) pulls the phase
function back by \(z\mapsto z-t\), sends factor \(x\) to \(x+t\),
and rotates the \(e_1,e_2\) plane by \(\pi t_1/16\).
These operations are unitary and additive, fix \(\Omega\) and give
covariance because \(c_{x+t}(z)=c_x(z-t)+t\) on the active phases.
There is no continuity requirement on these macroscopic translations.
Fixed physical translations can also act on the \(F\)- and \(Y\)-factors
by the measure-preserving diagonal action, which fixes the reference
vectors.

Each \(R_c\) fixes \(e_0\) and each \(W\) fixes the reference tensor.
Every word in low projections on \(\Omega\) therefore multiplies that
vector by the product of its low indicators. This gives all low
moments, including repetitions, and \eqref{eq:modelrho} gives
the claimed one-site law. At distance less than one, whenever both
sites are low their centers coincide. The two \(W\)'s commute and
neither acts on the other site's \(Y\)-factor, so the two site
algebras commute. At distance one the low events are disjoint.
For a noncommuting pair in \eqref{eq:lattice}, take \(0\) and
\(\lambda_0(1,1)\). Whenever zero is low the centers differ by this
vector. On the reference tensor the two lines in \(e_0^\perp\)
make angle \(\pi\lambda_0/16\), neither zero nor a right angle.
Rank-one projections onto these lines do not commute, since their
two products are nonzero with different ranges. The low phase has
positive measure. In the small example the same argument at \((4,0)\)
gives angle \(\pi/4\).

\subsection{Tubes and the exact interference term}

For \(0\le s<r_0\) put
\[
 Q_s^*(x)=\one_{\{\normp{x-c_x(z)}<r_0-s\}}\,
                R_{c_x(z)}W(\mathcal N_s(x))
\]
on low phases, zero elsewhere. Set it to zero for \(s\ge r_0\).
If \(0\le t<s\) and \(\normp{x-y}\le s-t\), activity at \(x\)
implies activity at \(y\) for \(t\), with the same center. Moreover
\(\mathcal N_t(y)\subseteq\mathcal N_s(x)\) by the triangle inequality,
proving \(Q_s^*(x)\le Q_t^*(y)\). At the same exponent two active
points in the same ball have distance \(<2r_0-2s\le1-2s\).
In distinct balls the distance exceeds the minimum center spacing
minus \(2r_0-2s\), hence exceeds \(1+2s\) in both constructions.
This proves the local commutation and extended orthogonality for
these projections. If \(\normp{x-y}<1-s\), the annulus at \(x\)
does not contain \(y\), and simultaneous activity of \(Q_s^*(x)\)
and \(P_y^*\) forces a common center. Thus \(Q_s^*(x)\) commutes
also with \(\rho_y^*\) there.

For \(y\in\mathcal N_s(x)\), \(y\) is high wherever \(Q_s^*(x)\)
is active. Indeed low points of the same ball are strictly closer
than \(2r_0-s\le1-s\), and low points of distinct balls are farther
than \(1+s\). The annulus projection fixes the \(y\)-factor at its
reference line. It follows that for every bounded Borel \(g\),
\begin{equation}\label{eq:modelcompress}
 Q_s^*(x)\rho_y^*(g)Q_s^*(x)=m(g)Q_s^*(x).
\end{equation}
The Haar distribution lifts to a measure invariant under all root
groups, so this compression implies the required root invariance.
For partition projections \(B_i\) with Haar cell masses \(m_i\),
\eqref{eq:modelcompress} and the two-squares argument give
\[
 0\le\sum_i B_i Q_s^*(x)B_i\le(\max_i m_i) I .
\]
Haar measure has smooth density on the compact eight-dimensional
space, so \(\max_i m_i=O(r^8)\) for mesh \(r\). In particular all
the bounds of Proposition~\ref{prop:pinch} and \eqref{eq:many} hold.
On the specified vector \(Q_s^*(x)B_i\Omega=m_i Q_s^*(x)\Omega\).
We therefore have the exact formula
\begin{equation}\label{eq:restore}
 \sum_{i\ne l}\langle B_i\Omega,Q_s^*(x) B_l\Omega\rangle
      =q_s^*\Big(1-\sum_i m_i^2\Big).
\end{equation}
The diagonal sum tends to zero while the unmeasured expectation is
unchanged.

Computing the phase areas gives, respectively,
\[
 q_s^*=\frac3{16}\max(1/32-s,0)^2,\qquad
 q_s^*=\frac{16}{81}(1-2s)^2\quad(0\le s<1/2).
\]
For the first expression the ratio to \((1-2s)^2\) is nonincreasing
since \(r_0<1/2\). For the second it is constant, giving equality
in the relative estimate. In \eqref{eq:clipped}, \(R\le411/400\)
implies \(1/[4(R^2-f_0^2)]\ge40000/164297>16/81\).
The smaller example has zero mass in that range of exponents.
The equality asserted here is in the relative tube estimate.
The power \(r^2\) in the measurement upper bound need not be sharp
in the model.

\subsection{Selected averages and words of arbitrary length}

Sample a fixed nondegenerate neutral segment at \(n\) distinct equally
spaced sites \(x_j\) with mesh tending to zero and endpoints tending
to those of the segment. Take a fixed real test \(f\) as in
Section~\ref{sec:coding}, with \(m(f)>\theta'\), which the Haar
volume estimate there permits. We show that the averages of
\(\rho_{x_j}^*(f)\) converge strongly with the same limit as
\begin{equation}\label{eq:riemann}
 \frac1n\sum_{j=1}^n\big(P_{x_j}^* L(f)+(I-P_{x_j}^*)m(f) I\big).
\end{equation}
On an elementary tensor let \(I_0\) be its finite set of nonreference
sites. The terms with \(x_j\in I_0\) contribute \(O(|I_0|/n)\) in
norm for fixed vector and test. For each other \(x_j\) the difference
has a centered factor \(f-m(f)\) at \(x_j\). The factor \(I-P_{x_j}^*\)
leaves that coordinate alone and cannot create a nonreference factor
at a previously unused site. Thus the error vectors for distinct
unused sites are orthogonal, and their average has norm \(O(n^{-1/2})\).

For a fixed phase, finitely many low balls can meet the segment.
Within each such ball the actual center is constant. Only sites of
\(I_0\) can affect the action of the \(W\)'s on the original tensor,
and each distance-one condition relative to a fixed site cuts the
segment into finitely many intervals and points, since the norm is
a maximum of finitely many linear forms. The sum \eqref{eq:riemann}
therefore converges on this tensor by Riemann integration and bounded
convergence in the phase. The same proof works if the segment
lies along a polygon edge, using the specified open balls and
closed annuli, with samples on the given line. Uniform boundedness
and density give strong convergence on the full space. Polynomials
of the averages converge strongly by telescoping and continuous
functions by uniform approximation on a common compact interval.

On phases where the segment misses the low set, the limiting average
is \(m(f)I\), so both \(G_0\) and the projection of \([0,\theta]\)
of that limit vanish there. All these operators commute with
multiplication by phase indicators. Two incompatible segments in
Section~\ref{sec:laws} have disjoint possible phase supports for
their selections. Their product with any intervening word in the
specified observations vanishes by moving those phase indicators
together. Translation unitaries, if present, can first be moved to
the right by covariance, after which the incompatibility is tested
at the resulting sites. This proves Proposition~\ref{prop:model}.
A direct sum over hexagon symmetries gives symmetric binary laws if
desired.\qed

\subsection{What the example leaves open}

The construction gives fixed-site representations and the stated
sampled averages. It supplies neither Weyl symbols and Hamiltonian
propagators nor the calculus of all moving microscopic separations.
The separate reference factors in \eqref{eq:modelspace} make this
distinction explicit. The example precludes deducing \(c>65/81\)
from just the listed record, inclusion and measurement constraints.
It gives no upper bound on the actual Haar weights of quantum limits.

For instance, an estimate forcing the sum in \eqref{eq:interference}
to tend to zero at one critical wall would exclude the behavior in
\eqref{eq:restore}. For the full carrier \(E\) it would imply \(p=0\).
Any argument using suppression in the measured state to reach that
conclusion needs additional control of interference in the original
state. Other dynamical information could also distinguish the model.
For periodic flats the order of limits alone presents a further
difficulty. Moving a probability on \(F\) transversely by \(1/T\)
in tubular charts gives measures converging weakly to it and missing
every fixed positive power tube eventually. One can choose a unit
normal on each of finitely many disjoint Borel pieces in such charts
and use the normal exponential map to make this precise. Even
eliminating all periodic mass would still leave the question of a
nonperiodic zero-entropy remainder. Full quantum unique ergodicity
remains open in this argument.

\section*{Scope of the finite verification}

The accompanying \texttt{verify.py} implements the finite enumerations
in Sections~\ref{sec:grid} and~\ref{sec:anchors}. It checks the cubic
slack on all admissible masks, the moment cancellations, the affine
identifications at both endpoints of the two formal shifts, and the
integer inequalities for every initial list. It also checks the
tile geometry, the four anchor counts, the 32 tests and the rational
inequalities in the two applications of Theorem~\ref{thm:window}.
As a separate algebraic check it expands
\(\det(CN(u)EN(v)-EN(v)CN(u))\) with the root in entry \((1,2)\).
Among the 1384 nonzero monomials the total degree in \(u,v\) is at
most three and the number of entries between blocks is even and at
least two. Further exact checks cover the lattice and area constants,
two noncommuting plane projections and finite examples of the
measurement calculation. The analytic estimates, rigidity input,
operator limits, planar area argument and infinite-dimensional
construction are outside the scope of these finite calculations.

\section*{Acknowledgments}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}